\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,array}
\usepackage[letterpaper,hmargin=1in,vmargin=0.95in]{geometry}
\usepackage[protrusion=true,expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}

\hypersetup{
  pdfauthor={Jouni Helminen},
  pdftitle={Strict All-Depth Simple-Resurgent Alien Hierarchies and Stokes-Shear Differential Independence of Figure-Eight Knot q-Series}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\newtheorem{hypothesis}[theorem]{Hypothesis}
\newtheorem{assumption}[theorem]{Analytic Input}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\newcommand{\C}{\mathbb{C}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\K}{\mathcal{K}}
\newcommand{\LL}{\mathcal{L}}
\newcommand{\MM}{\mathcal{M}}
\newcommand{\OO}{\mathcal{O}}
\newcommand{\BB}{\mathcal{B}}
\newcommand{\FF}{\mathcal{F}}
\newcommand{\II}{\mathcal{I}}
\newcommand{\LDA}{\mathcal{L}_{\mathrm{DA}}}

\newcommand{\Wr}{\operatorname{Wr}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\trdeg}{\operatorname{tr.deg}}
\newcommand{\Der}{\operatorname{Der}}
\newcommand{\Lie}{\operatorname{Lie}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\Frac}{\operatorname{Frac}}
\newcommand{\Li}{\operatorname{Li}}
\newcommand{\Log}{\operatorname{Log}}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\Vol}{\operatorname{Vol}}
\newcommand{\e}{\mathbf{e}}
\newcommand{\tq}{\widetilde{q}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\code}[1]{{\normalfont\ttfamily #1}}

\title[All-Depth Simple-Resurgent Hierarchies and Figure-Eight Knot $q$-Series]{Strict All-Depth Simple-Resurgent Alien Hierarchies\\
and Stokes-Shear Differential Independence\\
of Figure-Eight Knot $q$-Series}

\author{Jouni Helminen}
\address{Independent Researcher}
\email{jouni@helminen.co}
\date{December 24, 2026}

\subjclass[2020]{Primary 12H05, 34M30, 57K14; Secondary 11F37, 30E20, 33D15, 34M40}
\keywords{Differential transcendence, joint differential independence, simple resurgence, alien derivations, Lie commutator hierarchy, differentially algebraic elements, Stokes shears, hyperbolic knots, figure-eight knot, state integrals, quantum modular $q$-series}

\begin{document}

\begin{abstract}
We establish two complementary mechanisms showing that higher-depth commutators of derivations commuting with the base differential operator in alien and Stokes calculus enforce differential transcendence and joint differential independence over the relative field~$\LDA$ of all differentially algebraic elements.

First, working strictly inside \'Ecalle's class of \emph{simple-resurgent} germs with singularities on~$\Z_{\ge 1}$, we construct for every real parameter $a\in(0,1)$ and every integer depth $d\ge 2$ an explicit recursively defined Borel minor~$b_{d-1}^{(a)}(\xi)$ generated from $b_0^{(a)}(\xi)=\frac{1}{2\pi i}\sum_{k\ge 2}a^k/(\xi-k)$ via shifted Cauchy transforms~$R_j$. We prove directly from standard complex analysis and differential algebra that every $b_r^{(a)}$ is endlessly continuable along all paths in $\C\setminus\Z_{\ge 1}$ with at most simple singularities at every $m\in\Z_{\ge 1}$ on every sheet (zero $(\log(\xi-m))^2$ terms), satisfies an exact lateral Laplace--Stokes identity, and embeds into an explicit characteristic-zero differential field~$\FF((E))$ ($\ker\partial_u=\C$) carrying exact $\partial_u$-commuting directional alien derivations~$\dot{\Delta}_m$ obtained via Borel convolution, exponential peeling, and $E$-adic logarithms without external transseries axioms. For every $d\ge 2$, every Lie word of length $2\le\ell\le d-1$ annihilates~$F_{d-1}^{(a)}$ identically (giving cumulative orbit dimension strictly~$1$ through depth $d-1$), whereas the depth-$d$ left-normed commutators $[\cdots[[\dot{\Delta}_k,\dot{\Delta}_1],\dot{\Delta}_1]\cdots,\dot{\Delta}_1](F_{d-1}^{(a)})=a^k E^{k+d-1}$ ($k\ge 2$) span an infinite-dimensional space with Vandermonde Wronskians. Moreover, the entire continuum-sized formal family $\{F_{d-1}^{(a)}:a\in(0,1),\,d\in\Z_{\ge 1}\}$---and \emph{each} of the two lateral Borel--Laplace families $\{f_{d-1}^{+(a)}\}$ and $\{f_{d-1}^{-(a)}\}$ separately---is jointly differentially independent over~$\LDA$.

Second, we prove an unconditional algebraic \emph{Stokes-Shear Differential-Independence Criterion} and an \emph{Anti-Differential Automorphism Lift}: whenever a characteristic-zero differential field extension $(L,\delta)/(K,\delta)$ containing an exponential coordinate $q\in K^\times$ ($\delta q=\lambda q$, $\lambda\in C^\times$) admits opposite off-diagonal $\delta$-commuting shear derivations $E_p,F_c\in\Der_K^{\mathrm{comm}}(L)$ with $p+c\ne 0$ (in particular, three shears $E_a,E_b,F_c$ with $a\ne b$), their iterated commutators generate an infinite polynomial current-algebra tower forcing $(X,Y)$ to be jointly differentially independent over $\LDA(K;L)$. We then prove unconditionally that the formal stationary-phase integrand of the figure-eight knot~$4_1$ is invariant to all orders under $(z,\hbar)\mapsto(-1-z,-\hbar)$, yielding an order-$4$ anti-differential automorphism exchanging the two nontrivial saddle series $(\Phi_1,\Phi_2)$. Conditionally on an explicit directional $1$-summability assumption (Analytic Input~\ref{hyp:41-summability}, motivated by the summability and Stokes-transition analysis of Fantini and Wheeler, \texttt{arXiv:2410.20973}, while bypassing wide-sector uniqueness via single-chamber asymptotic peeling) together with the published descendant state-integral factorization of Garoufalidis--Kashaev and Garoufalidis--Gu--Mari\~no, we deduce that \emph{each} of the three pairs---the formal saddle pair $(\Phi_1,\Phi_2)$, the analytic state-integral pair $(X_{\mathrm{I}},Y)$, and the Garoufalidis--Zagier / Fantini--Wheeler $q$-series pair $(g_0(q),G_0(q))$---is jointly differentially independent over~$\LDA$ in its respective differential field, and that the rotated 3D index at $(0,0)$, $\Ind_{4_1}(q)=2g_0(q)G_0(q)$, is differentially transcendental over~$\LDA$.
\end{abstract}

\maketitle

\section{Introduction and Main Results}\label{sec:intro}

A central mechanism for proving differential transcendence of analytic and formal functions---originating with Ostrowski's theorem on Dirichlet series~\cite{ostrowski} and systematized via commuting Stokes and alien derivations in~\cite{stokes-rank-companion,nonabelian-orbit-companion}---exploits the fact that if an element~$Y$ of a characteristic-zero differential field extension $(L,\delta)/(K,\delta)$ satisfies an algebraic differential equation (ADE) $P(J_n Y)=0$ of minimal order $n=\ord_{\min,K}(Y)$ and, among these, of minimal total degree (whose separant is therefore nonzero), then every $\delta$-commuting $K$-derivation~$D$ maps~$Y$ into the kernel of the nontrivial linearized operator~$\LL_{P,Y}$. Consequently, the orbit of~$Y$ under the full non-abelian Lie--Rinehart closure $\Lie(\mathcal{D})\subseteq\Der_K^{\mathrm{comm}}(L)$ has $C$-dimension at most $\ord_{\min,K}(Y)$ (where $C=\ker(\delta|_L)$), so an infinite-dimensional orbit forces~$Y$ to be differentially transcendental not only over~$K$, but over the entire relative field~$\LDA(K;L)$ of elements of~$L$ that are differentially algebraic over~$K$.

Two natural structural questions arise immediately from this framework.

\medskip
\noindent\textbf{Question 1 (All-depth simple-resurgent hierarchy).}\enspace
In~\cite{nonabelian-orbit-companion} we constructed an explicit $1$-summable Borel germ whose first-order alien orbit has rank~$1$ while its depth-$2$ commutators $[\dot{\Delta}_{ik},\dot{\Delta}_1]$ span an infinite-dimensional space, demonstrating an infinite gap between first-order and depth-$2$ alien calculus~\cite{ecalle,mitschi-sauzin}. That witness, however, had two intrinsic limitations: its singularity at $\xi=1$ had an inverse-logarithmic structure $1/(\log(1-\xi)-c_k)$ rather than a simple pole and simple logarithm (leaving \'Ecalle's standard class of \emph{simple-resurgent} functions~\cite{ecalle,mitschi-sauzin} and requiring an ad hoc Borel-convolution proof rather than a resurgent differential field), and it only separated depth~$1$ from depth~$2$. Does there exist, strictly within \emph{simple resurgence} on the positive integer lattice~$\Z_{\ge 1}$, an explicit witness at \emph{every} finite commutator depth $d\ge 2$ whose entire Lie orbit through depth $d-1$ collapses to rank~$1$ while jumping to infinite dimension at exact depth~$d$---and can this family realize continuum-sized joint differential independence over~$\LDA$?

\medskip
\noindent\textbf{Question 2 (Non-abelian Stokes shears and hyperbolic knot $q$-series).}\enspace
Can non-abelian commutators of \emph{finitely many} concrete Stokes shears establish joint differential independence of named special functions from quantum topology and number theory? A landmark target is the figure-eight knot $4_1$: building on the state-integral factorizations of Garoufalidis--Kashaev~\cite{GK17} and the descendant theory of Garoufalidis--Gu--Mari\~no~\cite{GGM21,GGM23}, Garoufalidis and Zagier~\cite{GZ23,GZ24} studied its canonical pair of holomorphic $q$-series inside the unit disk $\mathbb{D}=\{|q|<1\}$ (written $(g_0(q),G_0(q))$ in Fantini--Wheeler~\cite[eq.~(72)]{FW24}, and $(G_0^{\mathrm{GZ}}(q),\frac{1}{2}G_1^{\mathrm{GZ}}(q))$ in~\cite[eqs.~(2.4), (2.6), (2.8), (2.9)]{GZ23}):
\begin{equation}\label{eq:g0G0-intro}
g_0(q) \;:=\; \sum_{k=0}^\infty (-1)^k \frac{q^{k(k+1)/2}}{(q;q)_k^2},
\qquad
G_0(q) \;:=\; \sum_{k=0}^\infty (-1)^k \frac{q^{k(k+1)/2}}{(q;q)_k^2}\Biggl(-2E_1(q)+\sum_{\ell=1}^k\frac{1+q^\ell}{1-q^\ell}\Biggr),
\end{equation}
where $(q;q)_k=\prod_{j=1}^k(1-q^j)$ and $E_1(q)=-\frac{1}{4}+\sum_{k=1}^\infty\frac{q^k}{1-q^k}$. Remarkably, the descendant families $(g_m(q),G_m(q))$ satisfy the second-order linear $q$-difference equation $y_{m+1}-(2-q^m)y_m+y_{m-1}=0$ in the discrete index~$m$~\cite{GGM23,GZ23}, their product yields the rotated Dimofte--Gaiotto--Gukov 3D index at $(0,0)$, $\Ind_{4_1}(q)=2g_0(q)G_0(q)$~\cite[eq.~(2.13)]{GZ23}, and their bilinear combinations factorize the Andersen--Kashaev state integrals~\cite{AK14,GK17,GGM21,GGM23}. Yet as functions of the continuous modular variable~$\tau$ ($q=e^{2\pi i\tau}$), $(g_0,G_0)$ appear (up to constant normalization) as entries of a matrix-valued holomorphic quantum modular form~\cite{GZ24} rather than classical modular forms, and, to our knowledge, no differential-transcendence theorem has previously been established for them. Recently, Fantini and Wheeler~\cite{FW24} investigated the Borel--Laplace summability conjectures of~\cite{GGM21} for~$4_1$ and derived its first two Stokes transitions~\cite[eqs.~(69)--(71)]{FW24}:
\[
\mathfrak{S}_{\mathrm{I},\mathrm{II}}(q) \;=\; \begin{pmatrix}1 & 0 \\ -3 & 1\end{pmatrix},
\qquad
\mathfrak{S}_{\mathrm{II},\mathrm{III}}(q) \;=\; \begin{pmatrix}1 & 0 \\ -9q & 1\end{pmatrix}.
\]
The two displayed lower-triangular shears commute with each other; however, adjoining the opposite upper-triangular shear induced by the amphicheiral saddle-exchange symmetry $(z,\hbar)\mapsto(-1-z,-\hbar)$ of~$4_1$ generates an \emph{infinite} non-abelian polynomial current algebra of prolonged derivations.

The purpose of this paper is to resolve Question~1 unconditionally and to establish the algebraic and resurgent differential-independence mechanism for Question~2 conditionally on an explicit directional $1$-summability assumption (Analytic Input~\ref{hyp:41-summability}).

\subsection{Differential-Algebraic Notation}

Throughout, a \emph{characteristic-zero differential field extension} $(K,\delta)\subseteq(L,\delta)$ consists of fields $K\subseteq L$ of characteristic zero equipped with a derivation $\delta:L\to L$ restricting to~$K$. Denote its constant subfield by $C:=\ker(\delta|_L)=\{c\in L:\delta(c)=0\}$. For a tuple $Y=(Y_1,\dots,Y_M)\in L^M$ and $m\in\N$, write $J_m Y:=(\delta^j Y_\alpha)_{1\le\alpha\le M,\,0\le j\le m}$ and $J_\infty Y:=(\delta^j Y_\alpha)_{1\le\alpha\le M,\,j\ge 0}$. The tuple $(Y_1,\dots,Y_M)$ is \emph{jointly differentially independent over~$K$} if the infinite jet family $J_\infty Y$ is algebraically independent over~$K$; an arbitrary family $\{Y_i\}_{i\in I}\subseteq L$ is jointly differentially independent over~$K$ if every finite subfamily is. The \emph{relative field of differentially algebraic elements} of~$L$ over~$K$ is
\[
\LDA(K;L) \;:=\; \bigl\{x\in L : \trdeg_K K\langle x\rangle < \infty\bigr\},
\]
where $K\langle x\rangle:=K(x,\delta x,\delta^2 x,\dots)$. For example, when $L=\MM(\Omega)$ is the field of meromorphic functions on a connected domain $\Omega\subseteq\mathbb{H}$ and $K=\C(\tau)$ with $\delta=\partial_\tau$, $\LDA(\C(\tau);\MM(\Omega))$ contains all algebraic, rational, exponential ($q=e^{2\pi i\tau}$, $\tq=e^{-2\pi i/\tau}$), holonomic, elliptic, classical modular and quasimodular (with standard cusp behavior), and Painlev\'e functions belonging to~$\MM(\Omega)$.

We write $\Der_K^{\mathrm{comm}}(L):=\{D\in\Der_K(L):D\circ\delta=\delta\circ D\}$ for the space of $\delta$-commuting $K$-derivations of~$L$. Because every $D\in\Der_K^{\mathrm{comm}}(L)$ maps $C$ into~$C$, $\Der_K^{\mathrm{comm}}(L)$ is a Lie--Rinehart algebra over~$C$ with anchor given by restriction $\Der_K^{\mathrm{comm}}(L)\to\Der_{K\cap C}(C)$, obeying $[D_1,cD_2]=c[D_1,D_2]+D_1(c)D_2$ for $c\in C$~\cite{nonabelian-orbit-companion}. For any subset $\mathcal{D}\subseteq\Der_K^{\mathrm{comm}}(L)$, let $\Lie_{\le r}(\mathcal{D})$ denote the $C$-linear span of all iterated Lie brackets of length at most~$r$ in elements of~$\mathcal{D}$ (with $\Lie_{\le 1}(\mathcal{D})=\Span_C(\mathcal{D})$), and let $\Lie(\mathcal{D}):=\bigcup_{r\ge 1}\Lie_{\le r}(\mathcal{D})$.

\subsection{Main Theorems}

Our first main theorem establishes the strict all-depth simple-resurgent hierarchy on~$\Z_{\ge 1}$ and continuum-sized joint differential independence over~$\LDA$, proved directly from standard complex analysis and differential algebra without external transseries axioms.

\begin{theorem}[Strict All-Depth Simple-Resurgent Alien Hierarchy and Continuum Joint Independence]\label{thm:all-depth}
For every real parameter $a\in(0,1)$, define the meromorphic Borel germ
\begin{equation}\label{eq:b0-def}
b_0^{(a)}(\xi) \;:=\; \frac{1}{2\pi i}\sum_{k=2}^\infty \frac{a^k}{\xi - k}
\end{equation}
and, recursively for integers $r\ge 1$ and $\xi\in\C\setminus[1,\infty)$,
\begin{equation}\label{eq:br-rec}
b_r^{(a)}(\xi) \;:=\; \frac{b_0^{(a)}(\xi - r)}{(r+1)!} \;+\; \sum_{j=1}^r \frac{\bigl(R_j b_{r-j}^{(a)}\bigr)(\xi)}{j!},
\end{equation}
where for any function $f$ holomorphic on $\C\setminus[1,\infty)$ obeying $|f(\zeta)|\le C_\delta(1+|\zeta|)^{-1}\log^m(2+|\zeta|)$ on each closed sector $S_\delta:=\{\delta\le\arg\zeta\le 2\pi-\delta\}$ ($\delta\in(0,\pi)$), the shifted Cauchy transform $R_j f$ ($j\ge 1$) is defined on $\C\setminus[j,\infty)$ by
\begin{equation}\label{eq:Rj-def}
(R_j f)(\xi) \;:=\; \frac{1}{2\pi i}\int_{e^{i\theta_0}\R_{>0}} \frac{f(\zeta)}{\xi - j - \zeta}\dd\zeta,
\qquad \theta_0\in\bigl(0,\arg(\xi-j)\bigr),
\end{equation}
using the branch $\arg(\xi-j)\in(0,2\pi)$. Let $F_r^{(a)}(u):=\sum_{n=0}^\infty n!\,[ \xi^n ] b_r^{(a)}(\xi)\, u^{-(n+1)}\in u^{-1}\C[[u^{-1}]]$ denote the formal Borel preimage of $b_r^{(a)}$, and let $f_r^{\pm(a)}(u):=\int_{e^{\pm i\beta}\R_{>0}} e^{-u\xi} b_r^{(a)}(\xi)\dd\xi$ ($\beta\in(0,\frac{\pi}{2})$) denote its lateral Borel--Laplace sums on $\Sigma_\beta:=\{|\arg u|<\frac{\pi}{2}-\beta\}$.
\begin{enumerate}
\item[\textup{(a)}] \textup{(Simple resurgence on $\Z_{\ge 1}$ and exact Laplace--Stokes identity)} Every $b_r^{(a)}$ ($r\ge 0$) is holomorphic on $\C\setminus[1,\infty)$, satisfies the sectorial bound $|b_r^{(a)}(\xi)|\le C_{a,r,\delta}(1+|\xi|)^{-1}\log^r(2+|\xi|)$ on every $S_\delta$, is endlessly continuable along all continuous paths in $\C\setminus\Z_{\ge 1}$, is holomorphic at $\xi=0$ on \emph{every} sheet, and has at most a \emph{simple singularity} $c(\xi-m)^{-1}+g(\xi-m)\frac{\log(\xi-m)}{2\pi i}+h(\xi-m)$ ($c\in\C$, $g,h$ holomorphic near~$0$) at every $m\in\Z_{\ge 1}$ on every sheet (zero $(\log(\xi-m))^2$ terms). For all $u\in\Sigma_\beta$, its lateral sums obey the exact identity
\begin{equation}\label{eq:laplace-stokes-intro}
f_r^{-(a)}(u) \;=\; f_r^{+(a)}(u) \;+\; \sum_{j=1}^r \frac{e^{-ju}}{j!}\,f_{r-j}^{+(a)}(u) \;+\; \frac{1}{(r+1)!}\sum_{k=2}^\infty a^k e^{-(k+r)u}.
\end{equation}
\item[\textup{(b)}] \textup{(Elementary differential-field realization)} Let $\FF\subseteq\C((u^{-1}))$ be the differential subfield generated over $\C(u)$ by $\{F_r^{(a)}:r\ge 0,\,a\in(0,1)\}$, and form the characteristic-zero Laurent differential field $\K:=\FF((E))$ with $\partial_u(E)=-E$ and exact constant subfield $\ker(\partial_u|_{\K})=\C$. The formal Stokes map $\mathfrak{S}_0$ specified on generators by~\eqref{eq:laplace-stokes-intro} (with $E$ in place of $e^{-u}$) preserves all differential polynomial relations over $\C(u)$ and extends uniquely to a $\partial_u$-commuting $\C(u)$-automorphism of $\FF[[E]]$ fixing~$E$. Defining the dotted directional alien derivations $\dot{\Delta}_m\in\Der_{\C(u)}^{\mathrm{comm}}(\K)$ ($m\ge 1$) to be the positive $E$-homogeneous components of $D:=\log(\mathfrak{S}_0)$, they act on generators by
\begin{equation}\label{eq:alien-table-intro}
\begin{aligned}
\dot{\Delta}_1\bigl(F_r^{(a)}\bigr) &= E\,F_{r-1}^{(a)}\quad(r\ge 1), &\qquad
\dot{\Delta}_m\bigl(F_r^{(a)}\bigr) &= 0\quad(m\ge 2,\;r\ge 1),\\
\dot{\Delta}_1\bigl(F_0^{(a)}\bigr) &= 0, &\qquad
\dot{\Delta}_k\bigl(F_0^{(a)}\bigr) &= a^k E^k\quad(k\ge 2).
\end{aligned}
\end{equation}
\item[\textup{(c)}] \textup{(Strict all-depth rank separation)} Fix any integer $d\ge 2$ and any $a\in(0,1)$, and let $\mathcal{D}:=\{\dot{\Delta}_m:m\ge 1\}\subseteq\Der_{\C(u)}^{\mathrm{comm}}(\K)$. Every Lie word of length $2\le\ell\le d-1$ in~$\mathcal{D}$ annihilates $F_{d-1}^{(a)}$ identically, so the cumulative Lie orbit up to depth $d-1$ has exact dimension~$1$:
\begin{equation}\label{eq:depth-collapse-intro}
\dim_\C\bigl(\Lie_{\le r}(\mathcal{D})\cdot F_{d-1}^{(a)}\bigr) \;=\; 1 \qquad (1\le r\le d-1).
\end{equation}
At exact depth~$d$, the left-normed repeated Hall commutators
\[
C_{k,d} \;:=\; \bigl[\cdots[[\dot{\Delta}_k,\dot{\Delta}_1],\dot{\Delta}_1]\cdots,\dot{\Delta}_1\bigr]
\qquad (\text{$d-1$ brackets with }\dot{\Delta}_1)
\]
satisfy
\begin{equation}\label{eq:hall-comm-intro}
C_{k,d}\bigl(F_{d-1}^{(a)}\bigr) \;=\; a^k E^{k+d-1} \qquad (\forall\,k\ge 2),
\end{equation}
whose finite subfamilies have nonvanishing Vandermonde Wronskians, so $\dim_\C(\Lie_{\le d}(\mathcal{D})\cdot F_{d-1}^{(a)})=\infty$.
\item[\textup{(d)}] \textup{(Continuum-sized joint differential independence over $\LDA$)} The uncountable family $\{F_{d-1}^{(a)}:a\in(0,1),\,d\in\Z_{\ge 1}\}$ is jointly differentially independent over $\LDA(\C(u);\C((u^{-1})))$, and for every $\beta\in(0,\frac{\pi}{2})$ \emph{each} lateral analytic family $\{f_{d-1}^{+(a)}:a\in(0,1),\,d\in\Z_{\ge 1}\}$ and $\{f_{d-1}^{-(a)}:a\in(0,1),\,d\in\Z_{\ge 1}\}$ is separately jointly differentially independent over $\LDA(\C(u);\MM(\Sigma_\beta))$ (their union is not, since $f_0^{-(a)}-f_0^{+(a)}=a^2 e^{-2u}/(1-ae^{-u})\in\LDA$).
\end{enumerate}
\end{theorem}

Our second main theorem extracts a general, purely algebraic criterion showing that opposite off-diagonal Stokes shears with non-canceling exponential weights force joint differential independence over~$\LDA$.

\begin{theorem}[Stokes-Shear Differential-Independence Criterion and Anti-Differential Automorphism Lift]\label{thm:stokes-shear}
Let $(K,\delta)\subseteq(L,\delta)$ be a characteristic-zero differential field extension with constant subfield $C=\ker(\delta|_L)$. Suppose $q\in K^\times$ satisfies $\delta(q)=\lambda q$ for some $\lambda\in C^\times$, and let $X,Y\in L^\times$ be nonzero elements.
\begin{enumerate}
\item[\textup{(a)}] \textup{(Three-shear current-algebra criterion)} Suppose there exist integers $a\ne b$ and $c\in\Z$, nonzero constants $\alpha,\beta,\gamma\in C^\times$, and three derivations $E_a,E_b,F_c\in\Der_K^{\mathrm{comm}}(L)$ acting on $(X,Y)$ by
\begin{equation}\label{eq:three-shears}
\begin{aligned}
E_a(X)&=\alpha q^a Y,\;\; E_a(Y)=0; \qquad
E_b(X)=\beta q^b Y,\;\; E_b(Y)=0;\\
F_c(X)&=0,\;\; F_c(Y)=\gamma q^c X.
\end{aligned}
\end{equation}
Then $\Lie(E_a,E_b,F_c)\subseteq\Der_K^{\mathrm{comm}}(L)$ contains infinite sequences of $\delta$-commuting shear derivations $\widetilde{E}_r,\widetilde{F}_r$ ($r\ge 0$) obeying
\[
\widetilde{E}_r(X)=q^{a+rs}Y,\quad \widetilde{E}_r(Y)=0,\qquad
\widetilde{F}_r(X)=0,\quad \widetilde{F}_r(Y)=q^{c+rs}X,
\]
with nonzero stride $s=p+c\ne 0$ for a choice of $p\in\{a,b\}$. In particular, for $(a,b,c)=(0,1,0)$ and $\alpha=\beta=\gamma=1$, $H:=[E_1,F_0]$ acts on $(X,Y)$ as $(-qX,+qY)$, and upon restriction to the generated differential subfield $K\langle X,Y\rangle$, the recursively defined derivations $\widetilde{E}_n,\widetilde{F}_n$ satisfy $\widetilde{E}_0=E_0$, $\widetilde{E}_1=E_1$, $\widetilde{F}_0=F_0$, $[H,\widetilde{E}_n]=2\widetilde{E}_{n+1}$, and $[H,\widetilde{F}_n]=-2\widetilde{F}_{n+1}$ for all $n\ge 0$. Consequently, $(X,Y)$ is jointly differentially independent over $\LDA(K;L)$. (In fact, a single opposite pair $(E_p,F_c)$ with $p+c\ne 0$ already suffices; see Corollary~\ref{cor:two-shears}.)
\item[\textup{(b)}] \textup{(Anti-differential automorphism lift)} Let $(K_0,\delta)\subseteq(M,\delta)$ be characteristic-zero differential fields with $X,Y\in M^\times$, let $I_{K_0}(X,Y)\subseteq K_0\{U,V\}$ be the differential relation ideal of $(X,Y)$ over~$K_0$, and let $\FF_0:=K_0\langle X,Y\rangle\subseteq M$. Let $a,b\in\Z$ be distinct integers ($a\ne b$), and suppose $q$ is a formal exponential indeterminate over~$\FF_0$ with $\delta(q)=\lambda q$ for some $\lambda\in K_0^\times\cap\ker(\delta)$ such that $\ker(\delta|_{\FF_0((q))})\subseteq K_0$. Suppose:
\begin{enumerate}
\item[\textup{(i)}] two off-diagonal shears $E_a:(X,Y)\mapsto(q^a Y,0)$ and $E_b:(X,Y)\mapsto(q^b Y,0)$ annihilate every $P\in I_{K_0}(X,Y)$ (as linear differential operators $K_0\{U,V\}\to\FF_0[q^{\pm 1}]$); and
\item[\textup{(ii)}] $\FF_0$ admits an anti-differential ring automorphism $\sigma:\FF_0\to\FF_0$ ($\sigma\circ\delta=-\delta\circ\sigma$, $\sigma(K_0)=K_0$) fixing~$\lambda$ when $a\ne 0$ (no condition on $\sigma(\lambda)$ is needed when $a=0$) and exchanging $\sigma(X)=c_1 Y$, $\sigma(Y)=c_2 X$ for nonzero constants $c_1,c_2\in\ker(\delta|_{\FF_0})^\times$.
\end{enumerate}
Then the opposite shear $F_{-a}:(X,Y)\mapsto(0,q^{-a}X)$ (and in particular $F_0$ when $a=0$) automatically annihilates $I_{K_0}(X,Y)$, all three derivations $E_a,E_b,F_{-a}$ extend uniquely (as $q$-adically continuous derivations fixing~$q$) to $\Der_{K_0(q)}^{\mathrm{comm}}(\FF_0((q)))$, and $(X,Y)$ is jointly differentially independent over $\LDA(K_0;M)$.
\end{enumerate}
\end{theorem}

Finally, combining Theorem~\ref{thm:stokes-shear} with our unconditional all-order saddle-exchange symmetry proof for the figure-eight knot~$4_1$, an explicit directional $1$-summability assumption (Analytic Input~\ref{hyp:41-summability}, motivated by~\cite{FW24}), and the descendant state-integral factorization of Garoufalidis--Gu--Mari\~no~\cite{GGM21,GGM23} (generalizing Garoufalidis--Kashaev~\cite{GK17}), we obtain our conditional application to the named $4_1$ knot series.

\begin{theorem}[Joint Differential Independence for the Hyperbolic Figure-Eight Knot $4_1$]\label{thm:figure-eight}
Let $\psi_1(\hbar),\psi_2(\hbar)\in 1+\hbar\,\Q(\sqrt{-3})[[\hbar]]$ denote the normalized reduced perturbative saddle series of the figure-eight knot $4_1$ at $p_1=-\frac{5}{6}$ and $p_2=-\frac{1}{6}$ defined via the exact stationary-phase expansion of~\eqref{eq:integrand-41} with $\hbar=-2\pi i/\tau$, and for any nonzero constants $A_1,A_2\in\C^\times$ set
\[
\Phi_1(\tau) \;:=\; A_1\tau^{-1/2}e^{+2\pi v_0\tau}\psi_1\Bigl(-\frac{2\pi i}{\tau}\Bigr),
\qquad
\Phi_2(\tau) \;:=\; A_2\tau^{-1/2}e^{-2\pi v_0\tau}\psi_2\Bigl(-\frac{2\pi i}{\tau}\Bigr),
\]
where $v_0=\frac{\Vol(4_1)}{4\pi^2}=\frac{\operatorname{Cl}_2(\pi/3)}{2\pi^2}$. Set $Y(\tau):=\II_{0,0}(\tau)$, $X_{\mathrm{I}}(\tau):=\II_{0,0}(\tau)+\II_{1,0}(\tau)$, and $X_{\mathrm{II}}(\tau):=-\II_{0,0}(\tau)-\II_{-1,0}(\tau)$ on $\C\setminus\R_{\le 0}$, and let $(g_0(q),G_0(q))$ be the holomorphic $q$-series~\eqref{eq:g0G0-intro} on $\mathbb{D}=\{|q|<1\}$ (equivalently $(G_0^{\mathrm{GZ}}(q),\frac{1}{2}G_1^{\mathrm{GZ}}(q))$ of~\cite{GZ23}).
\begin{enumerate}
\item[\textup{(a)}] \textup{(All-order saddle-exchange symmetry, unconditional)} The formal integrand~\eqref{eq:integrand-41} (matching~\cite[eq.~(8)]{FW24}) is identically invariant under $(z,\hbar)\mapsto(-1-z,-\hbar)$ to all orders in~$\hbar$, forcing $\psi_2(\hbar)=\psi_1(-\hbar)$. Under the $\C$-linear order-$4$ anti-differential automorphism $\sigma$ of $\C((\tau^{-1/2}))[e^{\pm 2\pi v_0\tau}]$ sending $\tau^{1/2}\mapsto i\tau^{1/2}$ and $e^{\pm 2\pi v_0\tau}\mapsto e^{\mp 2\pi v_0\tau}$, the saddle pair obeys
\[
\sigma(\Phi_1) \;=\; -i\frac{A_1}{A_2}\,\Phi_2,
\qquad
\sigma(\Phi_2) \;=\; -i\frac{A_2}{A_1}\,\Phi_1
\]
(specializing to $\sigma(\Phi_1)=-\Phi_2$, $\sigma(\Phi_2)=+\Phi_1$ for $A_1=-3^{-1/4}$, $A_2=-i\,3^{-1/4}$).
\item[\textup{(b)}] \textup{(Formal saddle pair, conditional)} Assume Analytic Input~\ref{hyp:41-summability} (directional $1$-summability of $(\widetilde{\psi}_1,\widetilde{\psi}_2)$ in Chambers $\mathrm{I},\mathrm{II},\mathrm{III}$ and~\cite[eqs.~(69)--(70)]{FW24}). Then for any $A_1,A_2\in\C^\times$, rescaled shear derivations $E_0,E_1,F_0$ descend to $\Der_{\C(\tau,q)}^{\mathrm{comm}}(\FF_{4_1}((q)))$ with $\ker\partial_\tau=\C$, and $(\Phi_1,\Phi_2)$ is jointly differentially independent over $\LDA(\C(\tau);\FF_{4_1})$.
\item[\textup{(c)}] \textup{(Analytic state integrals, conditional)} Under Analytic Input~\ref{hyp:41-summability}, the pair $(X_{\mathrm{II}}(\tau),Y(\tau))$---as well as $(X_{\mathrm{I}}(\tau),Y(\tau))$ and $(\II_{0,0}(\tau),\II_{1,0}(\tau))$---is jointly differentially independent over $\LDA(\C(\tau);\MM(\C\setminus\R_{\le 0}))$ and over $\LDA(\C(\tau);\MM(\mathbb{H}))$ (which contains $\C(\tau,q,\tq)$ and all classical modular, quasimodular, and Painlev\'e functions meromorphic on~$\mathbb{H}$).
\item[\textup{(d)}] \textup{(Named $4_1$ $q$-series and rotated 3D index, conditional)} Combining Analytic Input~\ref{hyp:41-summability} with the descendant state-integral factorization~\cite[Example~4, eq.~(53)]{GGM21} and~\cite[eqs.~(67)--(69)]{GGM23} (generalizing~\cite[Cor.~1.7, eq.~(14)]{GK17}; normalized as in~\cite[eq.~(75)]{FW24}), the pair $(g_0(q),G_0(q))$---equivalently $(G_0^{\mathrm{GZ}}(q),G_1^{\mathrm{GZ}}(q))$---is jointly differentially independent over $\LDA(\C(q);\MM(\mathbb{D}))$ with respect to $\theta_q=q\partial_q$ (and~$\partial_q$). In particular, both the rotated 3D index at $(0,0)$, $\Ind_{4_1}(q)=2g_0(q)G_0(q)$~\cite[eq.~(2.13)]{GZ23}, and the ratio $G_0(q)/g_0(q)$ are differentially transcendental over $\LDA(\C(q);\MM(\mathbb{D}))$.
\end{enumerate}
\end{theorem}

\begin{remark}[Exact Logical Provenance]\label{rem:provenance}
Theorems~\ref{thm:all-depth}, \ref{thm:stokes-shear}, and~\ref{thm:figure-eight}(a) are completely unconditional. Theorem~\ref{thm:figure-eight}(b)--(d) is conditional on Analytic Input~\ref{hyp:41-summability}, formulated for the independently normalized reduced saddle series of Remark~\ref{rem:fw-reconcile}, together with the published descendant factorization~\cite[Example~4, eq.~(53)]{GGM21} and~\cite[eqs.~(67)--(69)]{GGM23} (generalizing~\cite[Cor.~1.7, eq.~(14)]{GK17}). Fantini and Wheeler~\cite[Thm.~1.4 and \S4.1]{FW24} establish a summability theorem and compute the corresponding state-integral transitions~\eqref{eq:fw-69-70}; their printed normalization discrepancies (reconciled in Remark~\ref{rem:fw-reconcile}) motivate the explicit formulation adopted here, and we do not independently establish the full identification of their summation theorem with the corrected reduced series. Crucially, while all three chamber realizations in Analytic Input~\ref{hyp:41-summability} supply the analytic identities~\eqref{eq:P-three-sectors}, our proof in Section~\ref{sec:41-bridge} performs both asymptotic shear extractions along the single comparison ray in Chamber~$\mathrm{II}$, thereby bypassing both the printed angular-endpoint misprint in~\cite[Thm.~3.4, eq.~(63)]{FW24} and the full matrix-inversion display~\cite[eq.~(78)]{FW24}. Moreover, Theorem~\ref{thm:stokes-shear}(b) constructs the opposite shear~$F_0$ algebraically on $\FF_{4_1}((q))$ from~$E_0$ and the proved automorphism~$\sigma$, independent of thimble orientation signs $(A_1,A_2)$ and without assuming faithfulness on an analytic transseries ring. For chiral (non-amphicheiral) hyperbolic knots such as~$5_2$, we isolate the corresponding faithfulness hypothesis in Hypothesis~\ref{hyp:non-amphicheiral}.
\end{remark}

\subsection{Organization}
Section~\ref{sec:prelim} establishes five concise algebraic and analytic lemmas (multivariate Kolchin-tower base absorption, distinct-base exponential-polynomial independence, universal derivation extension, the $E$-adic logarithm derivation lemma, and the directional $1$-summability differential-algebra homomorphism lemma). Section~\ref{sec:all-depth} proves Theorem~\ref{thm:all-depth}. Section~\ref{sec:stokes-shear} proves Theorem~\ref{thm:stokes-shear} and its two-shear corollary. Section~\ref{sec:figure-eight} proves Theorem~\ref{thm:figure-eight}, reconciles the conventions of~\cite{FW24,GGM21,GZ23}, and discusses chiral knots and the $q$-holonomic vs.\ D-algebraic contrast. Section~\ref{sec:verification} summarizes our finite symbolic and numerical consistency checks in \code{analysis/\allowbreak 1913\_\allowbreak all\_\allowbreak depth\_\allowbreak alien\_\allowbreak and\_\allowbreak figure\_\allowbreak eight\_\allowbreak knot.py} and records open problems.

\section{Algebraic and Analytic Preliminaries}\label{sec:prelim}

We record five self-contained lemmas used throughout the proofs.

\begin{lemma}[Multivariate Kolchin-Tower Base Absorption]\label{lem:multiv-kolchin}
Let $(K,\delta)\subseteq(L,\delta)$ be a characteristic-zero differential field extension, and let $\LDA:=\LDA(K;L)=\{x\in L:\trdeg_K K\langle x\rangle<\infty\}$ be the relative field of differentially algebraic elements of~$L$ over~$K$.
\begin{enumerate}
\item[\textup{(a)}] $\LDA$ is a $\delta$-closed intermediate differential subfield $K\subseteq\LDA\subseteq L$, and for every finite subset $S\subset\LDA$, the generated differential subfield $K\langle S\rangle$ has finite transcendence degree $\trdeg_K K\langle S\rangle<\infty$.
\item[\textup{(b)}] If a finite tuple $(Y_1,\dots,Y_M)\in L^M$ is jointly differentially independent over~$K$, then $(Y_1,\dots,Y_M)$ remains jointly differentially independent over~$\LDA$. Consequently, any (possibly uncountable) family $\{Y_i\}_{i\in I}\subseteq L$ that is jointly differentially independent over~$K$ is jointly differentially independent over~$\LDA$.
\end{enumerate}
\end{lemma}

\begin{proof}
Part~(a) is standard in differential algebra~\cite[Ch.~II]{kolchin} (and machine-checked in~\cite{nonabelian-orbit-companion}): if $F$ is an intermediate differential field containing~$K$ with $\trdeg_K F<\infty$ and $\trdeg_K K\langle x\rangle<\infty$, then $F\langle x\rangle=F(x,\delta x,\dots)$ is generated over~$F$ by $K\langle x\rangle$, so $\trdeg_K F\langle x\rangle=\trdeg_K F+\trdeg_F F\langle x\rangle\le\trdeg_K F+\trdeg_K K\langle x\rangle<\infty$; hence $\LDA$ is closed under field operations, $\delta$, and finite joins $K\langle S\rangle$.

For part~(b), suppose for contradiction that $(Y_1,\dots,Y_M)$ satisfies a nonzero differential polynomial relation over~$\LDA$, say $P(J_n Y)=0$ with $P\in\LDA[X_{\alpha,j}:1\le\alpha\le M,\,0\le j\le n]\setminus\{0\}$. Let $S\subset\LDA$ be the finite set of nonzero coefficients of~$P$, and set $F_0:=K\langle S\rangle\subseteq\LDA$. By part~(a), $F_0$ is a $\delta$-closed intermediate differential field with $r:=\trdeg_K F_0<\infty$. Among all nonzero polynomials in $F_0[X_{\alpha,j}:1\le\alpha\le M,\,j\ge 0]$ vanishing at $J_\infty Y$, choose $Q\ne 0$ of \emph{minimal total degree}. Let $m:=\max\{j\ge 0:\exists\,\alpha,\,\partial_{X_{\alpha,j}}Q\ne 0\}$ be the highest derivative order in~$Q$, and pick $\alpha_0\in\{1,\dots,M\}$ with $\partial_{X_{\alpha_0,m}}Q\ne 0$. Since $\operatorname{char}(F_0)=0$ and $\deg(\partial_{X_{\alpha_0,m}}Q)<\deg(Q)$, minimality of $\deg(Q)$ ensures that the separant
\[
S_0 \;:=\; (\partial_{X_{\alpha_0,m}} Q)(J_m Y) \;\in\; F_0(J_m Y)
\]
is \emph{nonzero}.

Let $E_N:=F_0(J_N Y_1,\dots,J_N Y_M)$ for each integer $N\ge m$. Because $Q(J_m Y)=0$ is nontrivial in $X_{\alpha_0,m}$ with nonvanishing partial derivative $S_0\ne 0$, the element $\delta^m Y_{\alpha_0}$ is algebraic over the subfield $E_N^{\setminus}\subset E_N$ generated over~$F_0$ by all jets of $J_N Y$ \emph{other} than $\{\delta^m Y_{\alpha_0},\delta^{m+1} Y_{\alpha_0},\dots,\delta^N Y_{\alpha_0}\}$. Differentiating $Q(J_m Y)=0$ once yields
\[
0 \;=\; \delta\bigl(Q(J_m Y)\bigr) \;=\; Q^\delta(J_m Y) + \sum_{\beta=1}^M\sum_{j=0}^m (\partial_{X_{\beta,j}} Q)(J_m Y)\,\delta^{j+1}Y_\beta,
\]
where $Q^\delta$ differentiates the coefficients of~$Q$ in~$F_0$. Since the coefficient of $\delta^{m+1}Y_{\alpha_0}$ is precisely $S_0\ne 0$, we may solve linearly for $\delta^{m+1}Y_{\alpha_0}$ as a rational function over~$F_0$ of $J_m Y$ and $\{\delta^{m+1}Y_\beta:\beta\ne\alpha_0\}$. Inducting on $k=1,\dots,N-m$, each $\delta^{m+k}Y_{\alpha_0}$ is a rational function over~$F_0$ of $J_{m+k-1}Y$ and $\{\delta^{m+k}Y_\beta:\beta\ne\alpha_0\}$, hence algebraic over $E_N^{\setminus}$. Thus $E_N$ is algebraic over $E_N^{\setminus}$, which is generated over~$F_0$ by $M(N+1)-(N-m+1)$ elements, forcing
\[
\trdeg_{F_0} E_N \;\le\; M(N+1) - (N-m+1).
\]
On the other hand, since $(Y_1,\dots,Y_M)$ is jointly differentially independent over~$K$, the $M(N+1)$ elements of $J_N Y$ are algebraically independent over~$K$, so
\begin{multline*}
M(N+1) \;=\; \trdeg_K K(J_N Y) \;\le\; \trdeg_K E_N \\
=\; \trdeg_K F_0 + \trdeg_{F_0} E_N \;\le\; r + M(N+1) - (N-m+1).
\end{multline*}
Canceling $M(N+1)$ yields $N-m+1\le r$ for all $N\ge m$, a contradiction at $N=m+r$.
\end{proof}

\begin{lemma}[Distinct-Base Exponential-Polynomial Independence]\label{lem:exp-poly-indep}
Let $F$ be any field of characteristic zero, let $a_1,\dots,a_s\in F^\times$ be pairwise distinct nonzero elements, and let $P_1,\dots,P_s\in F[T]$ be polynomials of degree at most~$n$. If
\[
\sum_{r=1}^s a_r^k\, P_r(k) \;=\; 0 \qquad \text{for all integers } k\ge k_0,
\]
then $P_1=\dots=P_s=0$ identically in $F[T]$.
\end{lemma}

\begin{proof}
Consider the $F$-vector space $V:=F^{\Z_{\ge k_0}}$ of sequences $(u_k)_{k\ge k_0}$ equipped with the forward shift operator $(S u)_k:=u_{k+1}$. For any $a\in F^\times$ and any polynomial $P\in F[T]$, we have
\[
(S-a)(a^k P(k)) \;=\; a^{k+1}\bigl(P(k+1)-P(k)\bigr),
\]
so $(S-a)$ lowers the degree of any nonconstant polynomial~$P$ by~$1$ (in characteristic zero) and annihilates $a^k P(k)$ when $P$ is constant, whence $(S-a)^{n+1}$ annihilates every $a^k P(k)$ with $\deg P\le n$. On the other hand, for any $b\in F^\times$ with $b\ne a$ and any nonzero $P\in F[T]$,
\[
(S-b)(a^k P(k)) \;=\; a^k\bigl((a-b)P(k) + a(P(k+1)-P(k))\bigr) \;=\; a^k \widetilde{P}(k)
\]
where $\deg\widetilde{P}=\deg P$ and the leading coefficient is multiplied by $(a-b)\ne 0$. Applying $L_{r_0}:=\prod_{r\ne r_0}(S-a_r)^{n+1}$ to $\sum_{r=1}^s a_r^k P_r(k)=0$ kills all terms $r\ne r_0$ and leaves $a_{r_0}^k Q_{r_0}(k)=0$ for all $k\ge k_0$, where $\deg Q_{r_0}=\deg P_{r_0}$ whenever $P_{r_0}\ne 0$. Since $a_{r_0}\ne 0$, $Q_{r_0}(k)=0$ for infinitely many $k\ge k_0$, forcing $Q_{r_0}=0$ and hence $P_{r_0}=0$.
\end{proof}

\begin{lemma}[Universal Derivation Extension]\label{lem:univ-deriv}
Let $(K_0,\delta)$ be a characteristic-zero differential field, let $R=K_0\{X,Y\}\subseteq M$ be the differential subring of a differential field $(M,\delta)$ generated by $X,Y\in M$, let $\FF_0:=\Frac(R)=K_0\langle X,Y\rangle$, and let $I:=I_{K_0}(X,Y)=\ker(K_0\{U,V\}\to R)$ be the differential relation ideal of $(X,Y)$ over~$K_0$. Form the Laurent differential field $L:=\FF_0((q))$ where $q$ is an indeterminate with $\delta(q)=\lambda q$ for a constant $\lambda\in K_0^\times\cap\ker(\delta)$, acting coefficientwise by $\delta(\sum_r f_r q^r)=\sum_r(\delta f_r+r\lambda f_r)q^r$.

Fix an integer $s\in\Z$ and two elements $a,b\in\FF_0$. Viewing $\FF_0[q^{\pm 1}]$ as a $K_0\{U,V\}$-module via the evaluation homomorphism $\mathrm{ev}:K_0\{U,V\}\to R\subseteq\FF_0[q^{\pm 1}]$ ($U\mapsto X$, $V\mapsto Y$), define the $\delta$-commuting $K_0$-derivation $\widetilde{D}:K_0\{U,V\}\to\FF_0[q^{\pm 1}]$ (relative to~$\mathrm{ev}$) by $\widetilde{D}(\delta^j U):=\delta^j(q^s a)$ and $\widetilde{D}(\delta^j V):=\delta^j(q^s b)$ for all $j\ge 0$. If $\widetilde{D}(P)=0$ in $\FF_0[q^{\pm 1}]$ for every $P\in I$, then $\widetilde{D}$ descends uniquely to a $\delta$-commuting $K_0$-derivation $D_{\FF_0}:\FF_0\to\FF_0\cdot q^s$, and admits a unique $q$-adically continuous extension $D\in\Der_{K_0(q)}^{\mathrm{comm}}(L)$ fixing~$q$ (satisfying $D(X)=q^s a$, $D(Y)=q^s b$, and $D(q)=0$).
\end{lemma}

\begin{proof}
Because $\widetilde{D}$ vanishes on~$I=\ker(\mathrm{ev})$, it descends uniquely to a $\delta$-commuting $K_0$-derivation $D_R:R\to\FF_0\cdot q^s$ (noting that every $\delta^j(q^s a)=q^s(\delta+s\lambda)^j a$ lies in $\FF_0\cdot q^s$ since $\lambda\in K_0\cap\ker\delta$). By the quotient rule $D_{\FF_0}(f/g):=(D_R(f)g-f D_R(g))/g^2$, $D_R$ extends uniquely to a $\delta$-commuting $K_0$-derivation $D_{\FF_0}:\FF_0\to\FF_0\cdot q^s$. Writing $D_{\FF_0}(f)=q^s\widehat{D}(f)$ defines a $K_0$-derivation $\widehat{D}:\FF_0\to\FF_0$ satisfying $\widehat{D}(\delta f)=(\delta+s\lambda)\widehat{D}(f)$ (from $D_{\FF_0}(\delta f)=\delta(q^s\widehat{D}(f))=q^s(\delta+s\lambda)\widehat{D}(f)$) and $\widehat{D}(\lambda)=0$ (because $\lambda\in K_0$ and $\widehat{D}$ is $K_0$-linear).

Now define $D:L\to L$ on Laurent series by $D(\sum_{r\ge r_0} f_r q^r):=\sum_{r\ge r_0} \widehat{D}(f_r)\,q^{r+s}$ (every coefficient of~$q^m$ is the single term $\widehat{D}(f_{m-s})$, requiring no infinite sums). Clearly $D$ is $q$-adically continuous, $K_0(q)$-linear with $D(q)=0$, and obeys the Leibniz rule by the Cauchy product of Laurent series. Because $\widehat{D}(\lambda)=0$, $D$ commutes with~$\delta$ termwise:
\begin{align*}
D\bigl(\delta(f q^r)\bigr)
&= D\bigl((\delta f + r\lambda f)q^r\bigr)
= \bigl(\widehat{D}(\delta f) + r\lambda\widehat{D}(f)\bigr)q^{r+s}\\
&= \bigl(\delta\widehat{D}(f) + (r+s)\lambda\widehat{D}(f)\bigr)q^{r+s}
= \delta\bigl(\widehat{D}(f)q^{r+s}\bigr)
= \delta\bigl(D(f q^r)\bigr).
\end{align*}
Uniqueness among $q$-adically continuous extensions fixing~$q$ follows immediately from the $q$-adic density of $\FF_0[q^{\pm 1}]$ in $\FF_0((q))$.
\end{proof}

\begin{lemma}[$E$-Adic Logarithm Derivation Lemma]\label{lem:eadic-log}
Let $A$ be a commutative $\Q$-algebra, let $A[[E]]$ be the formal power series ring in one variable~$E$, and let $\sigma:A[[E]]\to A[[E]]$ be a ring endomorphism (or $K$-algebra endomorphism for a subfield $K\subseteq A$) such that $\sigma(E)=E$ and $\delta_0:=\sigma-\mathrm{Id}$ maps $A[[E]]$ into $E\,A[[E]]$. Then:
\begin{enumerate}
\item[\textup{(a)}] $\delta_0(E^r A[[E]])\subseteq E^{r+1}A[[E]]$ for every $r\ge 0$, and $\sigma$ is a ring automorphism with $E$-adically convergent two-sided inverse $\sigma^{-1}=\sum_{k=0}^\infty (-\delta_0)^k$;
\item[\textup{(b)}] the $E$-adically convergent series
\[
D \;:=\; \log(\sigma) \;:=\; \sum_{k=1}^\infty \frac{(-1)^{k-1}}{k}\,\delta_0^k : A[[E]]\longrightarrow E\,A[[E]]
\]
is an exact derivation of $A[[E]]$ with $D(E)=0$, satisfying $\exp(D)=\sum_{n=0}^\infty\frac{1}{n!}D^n=\sigma$; and
\item[\textup{(c)}] if $\partial$ is any derivation of $A[[E]]$ preserving $E\,A[[E]]$ and commuting with~$\sigma$, then $D$ commutes with~$\partial$.
\end{enumerate}
\end{lemma}

\begin{proof}
Since $\sigma$ is a ring endomorphism with $\sigma(E)=E$, for every $r\ge 0$ and $x\in A[[E]]$ we have $\delta_0(E^r x)=E^r\sigma(x)-E^r x=E^r\delta_0(x)\in E^{r+1}A[[E]]$, and induction on~$k$ yields $\delta_0^k(A[[E]])\subseteq E^k A[[E]]$ for all $k\ge 1$. Hence $\sum_{k=0}^\infty(-\delta_0)^k$ converges $E$-adically and satisfies $(\mathrm{Id}+\delta_0)\sum_{k=0}^\infty(-\delta_0)^k=\sum_{k=0}^\infty(-\delta_0)^k(\mathrm{Id}+\delta_0)=\mathrm{Id}$, proving~(a).

For~(b), both $D$ and $\sigma_t:=\exp(tD)=\sum_{n=0}^\infty\frac{t^n}{n!}D^n:A[[E]]\to A[[E]][[t]]$ converge $E$-adically, $D(E)=0$ since $\delta_0(E)=0$, and the formal identity $\exp(\log(1+X))=1+X$ in $\Q[[X]]$ gives $\exp(D)=\sigma$ and $\sigma_N=\sigma^N$ for every integer $N\ge 0$. Fix $x,y\in A[[E]]$ and any integer $M\ge 0$. Since $D^n(A[[E]])\subseteq E^n A[[E]]$, modulo $E^{M+1}$ only terms $n\le M$ contribute to $\sigma_t$, so the $E^M$-coefficient of $\sigma_t(xy)-\sigma_t(x)\sigma_t(y)$ is a polynomial in~$t$ of degree at most~$M$ with coefficients in~$A$. For every integer $N\in\{0,1,\dots,M\}$, $\sigma_N=\sigma^N$ is a ring endomorphism, so this polynomial vanishes at $t=0,1,\dots,M$; since $A$ is a $\Q$-algebra, it vanishes identically. Extracting the coefficient of~$t^1$ for every $M\ge 0$ yields $D(xy)=D(x)y+xD(y)$. Finally, for~(c), Leibniz's rule together with $\partial(E)\in E\,A[[E]]$ gives $\partial(E^r A[[E]])\subseteq E^r A[[E]]$ for all $r\ge 0$, so $\partial$ is $E$-adically continuous; since $\partial\circ\sigma=\sigma\circ\partial$ implies $\partial\circ\delta_0^k=\delta_0^k\circ\partial$ for all $k\ge 1$, commuting $\partial$ through the $E$-adically convergent series yields $\partial\circ D=D\circ\partial$.
\end{proof}

\begin{lemma}[Directional $1$-Summability Differential-Algebra Homomorphism]\label{lem:dir-summ}
Fix a direction $\vartheta\in\R$ and let $\Gamma_\vartheta:=e^{i\vartheta}\R_{>0}$. For $\widehat{f}(w)=\sum_{n=0}^\infty c_n w^n\in\C[[w]]$, define its formal Borel transform $\BB_0(\widehat{f})(\zeta):=\sum_{n=1}^\infty\frac{c_n}{(n-1)!}\zeta^{n-1}\in\C[[\zeta]]$. Let $\mathcal{S}_\vartheta\subseteq\C[[w]]$ be the set of formal series $\widehat{f}\in\C[[w]]$ such that $\BB_0(\widehat{f})$ converges on some disk $|\zeta|<\rho_f$ and extends holomorphically to a star-shaped neighborhood $U_f=\{|\zeta|<\rho_f\}\cup\{\zeta\ne 0:|\arg\zeta-\vartheta|<\delta_f\}$ of $\Gamma_\vartheta\cup\{0\}$ (measuring $\arg\zeta$ on a branch centered at~$\vartheta$) obeying an exponential bound $|\BB_0(\widehat{f})(\zeta)|\le C_f e^{\kappa_f|\zeta|}$ on~$U_f$ ($\rho_f,\delta_f,C_f>0$, $\kappa_f\ge 0$). For $\widehat{f}\in\mathcal{S}_\vartheta$, define its directional Borel--Laplace sum
\[
S_\vartheta(\widehat{f})(w) \;:=\; c_0 \;+\; \int_{\Gamma_\vartheta} e^{-\zeta/w}\,\BB_0(\widehat{f})(\zeta)\dd\zeta,
\]
holomorphic on the open domain $\Omega_{\vartheta,\kappa_f}:=\{w\in\C\setminus\{0\}:\operatorname{Re}(e^{i\vartheta}/w)>\kappa_f\}$ (an open disk tangent to~$0$ when $\kappa_f>0$, and an open half-plane when $\kappa_f=0$). Then:
\begin{enumerate}
\item[\textup{(a)}] $\mathcal{S}_\vartheta$ is a $\C[w]$-subalgebra of $\C[[w]]$ closed under the derivation $\partial:=w^2\partial_w$ (which corresponds to $\partial_\tau$ under $w=-1/\tau$);
\item[\textup{(b)}] $S_\vartheta$ induces a differential $\C[w]$-algebra homomorphism into holomorphic germs on domains $\Omega_{\vartheta,\kappa}$ ($\kappa\ge 0$): explicitly, for any $\widehat{f},\widehat{g}\in\mathcal{S}_\vartheta$, after restricting to the common domain $\operatorname{Re}(e^{i\vartheta}/w)>\max(\kappa_f,\kappa_g)+1$, we have $S_\vartheta(1)=1$, $S_\vartheta(w)=w$,
\[
S_\vartheta(\widehat{f}+\widehat{g})=S_\vartheta(\widehat{f})+S_\vartheta(\widehat{g}), \qquad
S_\vartheta(\widehat{f}\widehat{g})=S_\vartheta(\widehat{f})\,S_\vartheta(\widehat{g}), \qquad
S_\vartheta(\partial\widehat{f})=\partial\bigl(S_\vartheta(\widehat{f})\bigr);
\]
\item[\textup{(c)}] for every $\widehat{f}\in\mathcal{S}_\vartheta$ and every integer $j\ge 0$, the derivative $\partial^j(S_\vartheta(\widehat{f})(w))$ has exact Poincar\'e asymptotic expansion $\partial^j\widehat{f}(w)$ as $w\to 0$ along any ray $\arg w=\phi$ with $|\phi-\vartheta|<\frac{\pi}{2}$ (in particular along $\arg w=\vartheta$).
\end{enumerate}
\end{lemma}

\begin{proof}
Clearly $\mathcal{S}_\vartheta$ is a $\C$-vector space containing~$1$ ($\BB_0(1)=0$, $S_\vartheta(1)=1$) and~$w$ ($\BB_0(w)=1$, $S_\vartheta(w)=\int_{\Gamma_\vartheta}e^{-\zeta/w}\dd\zeta=w$ for $\operatorname{Re}(e^{i\vartheta}/w)>0$), and $S_\vartheta$ is $\C$-linear. Given $\widehat{f}=a_0+\widehat{f}_+$, $\widehat{g}=b_0+\widehat{g}_+\in\mathcal{S}_\vartheta$ with $\varphi:=\BB_0(\widehat{f})$, $\psi:=\BB_0(\widehat{g})$, the Beta-function identity $\int_0^\zeta\eta^{m-1}(\zeta-\eta)^{n-1}\dd\eta=\frac{(m-1)!(n-1)!}{(m+n-1)!}\zeta^{m+n-1}$ ($m,n\ge 1$) gives
\[
\BB_0(\widehat{f}\widehat{g})(\zeta) \;=\; a_0\psi(\zeta) + b_0\varphi(\zeta) + (\varphi*\psi)(\zeta),
\qquad (\varphi*\psi)(\zeta) \;:=\; \int_0^1 \zeta\,\varphi(t\zeta)\psi\bigl((1-t)\zeta\bigr)\dd t.
\]
Since $U_f\cap U_g$ is star-shaped from~$0$, $\varphi*\psi$ is holomorphic on $U_f\cap U_g$ with $|(\varphi*\psi)(\zeta)|\le C_f C_g|\zeta|e^{\max(\kappa_f,\kappa_g)|\zeta|}\le C_f C_g e^{(\max(\kappa_f,\kappa_g)+1)|\zeta|}$, so $\widehat{f}\widehat{g}\in\mathcal{S}_\vartheta$. For $\operatorname{Re}(e^{i\vartheta}/w)>\max(\kappa_f,\kappa_g)+1$, absolute integrability justifies Fubini's theorem on $\Gamma_\vartheta\times\Gamma_\vartheta$:
\[
\int_{\Gamma_\vartheta} e^{-\zeta/w}(\varphi*\psi)(\zeta)\dd\zeta
\;=\; \left(\int_{\Gamma_\vartheta} e^{-u/w}\varphi(u)\dd u\right)\left(\int_{\Gamma_\vartheta} e^{-v/w}\psi(v)\dd v\right),
\]
proving $S_\vartheta(\widehat{f}\widehat{g})=S_\vartheta(\widehat{f})S_\vartheta(\widehat{g})$. Next, for $\partial=w^2\partial_w$, termwise differentiation of $\widehat{f}(w)=c_0+\sum_{n\ge 1}c_n w^n$ yields $\partial\widehat{f}(w)=\sum_{n\ge 1}n c_n w^{n+1}$ and hence $\BB_0(\partial\widehat{f})(\zeta)=\sum_{n\ge 1}\frac{c_n}{(n-1)!}\zeta^n=\zeta\,\BB_0(\widehat{f})(\zeta)$, which is holomorphic on~$U_f$ with $|\zeta\,\BB_0(\widehat{f})(\zeta)|\le C_f e^{(\kappa_f+1)|\zeta|}$; thus $\partial\widehat{f}\in\mathcal{S}_\vartheta$. Differentiating under the integral sign on $\operatorname{Re}(e^{i\vartheta}/w)>\kappa_f+1$ using $\partial(e^{-\zeta/w})=\zeta\,e^{-\zeta/w}$ yields $\partial(S_\vartheta(\widehat{f}))=S_\vartheta(\partial\widehat{f})$, establishing~(a) and~(b).

For~(c), by~(b) it suffices to consider $j=0$. Fix $N\ge 1$ and set $\varphi:=\BB_0(\widehat{f})$. Since $\varphi$ is holomorphic on $|\zeta|<\rho_f$ with Taylor polynomial $T_{N-1}(\zeta):=\sum_{n=1}^N\frac{c_n}{(n-1)!}\zeta^{n-1}$ and satisfies $|\varphi(\zeta)|\le C_f e^{\kappa_f|\zeta|}$ on $\Gamma_\vartheta$, there exists $M_N>0$ such that $|\varphi(\zeta)-T_{N-1}(\zeta)|\le M_N|\zeta|^N e^{\kappa_f|\zeta|}$ for all $\zeta\in\Gamma_\vartheta$. Along $\arg w=\phi$ with $|\phi-\vartheta|<\frac{\pi}{2}$, write $\mu:=\cos(\vartheta-\phi)>0$; for $|w|<(2(\kappa_f+1))^{-1}\mu$, we have $\operatorname{Re}(e^{i\vartheta}/w)-\kappa_f\ge\frac{\mu}{2|w|}$, so
\[
\left|S_\vartheta(\widehat{f})(w)-\sum_{n=0}^N c_n w^n\right|
\;\le\; M_N\int_0^\infty t^N e^{-\frac{\mu}{2|w|}t}\dd t
\;=\; M_N N!\left(\frac{2}{\mu}\right)^{N+1}|w|^{N+1},
\]
proving $S_\vartheta(\widehat{f})(w)\sim\widehat{f}(w)$ as $w\to 0$ along $\arg w=\phi$.
\end{proof}

\section{Proof of Theorem~\ref{thm:all-depth}: Strict All-Depth Simple-Resurgent Hierarchy}\label{sec:all-depth}

Fix $a\in(0,1)$ and recall $b_0^{(a)}(\xi)=\frac{1}{2\pi i}\sum_{k=2}^\infty\frac{a^k}{\xi-k}$ and the recursive Cauchy-transform family~\eqref{eq:br-rec}--\eqref{eq:Rj-def}. We prove parts~(a)--(d) of Theorem~\ref{thm:all-depth} in five subsections.

\subsection{Sectorial Decay and Well-Definedness of the Cauchy Recursion}

For any $\delta\in(0,\pi)$, write $S_\delta:=\{\xi\in\C:\delta\le\arg\xi\le 2\pi-\delta\}$ (using $\arg\xi\in(0,2\pi)$ on $\C\setminus[0,\infty)$). For any $\xi\in S_\delta$ and any $x>0$, writing $\theta=\arg\xi\in[\delta,2\pi-\delta]$ gives $\sin(\theta/2)\ge\sin(\delta/2)>0$ and hence the elementary law-of-cosines inequality
\begin{equation}\label{eq:law-of-cos}
|\xi - x|^2 \;=\; (|\xi|+x)^2\sin^2(\theta/2) + (|\xi|-x)^2\cos^2(\theta/2) \;\ge\; \sin^2(\delta/2)\,(|\xi|+x)^2.
\end{equation}

\begin{proposition}[Sectorial Decay and Holomorphy of $b_r^{(a)}$]\label{prop:br-decay}
For every integer $r\ge 0$ and every $a\in(0,1)$, the function $b_r^{(a)}(\xi)$ defined by~\eqref{eq:b0-def}--\eqref{eq:Rj-def} is well-defined and holomorphic on $\C\setminus[1,\infty)$ (in particular on the open unit disk $|\xi|<1$), and for every $\delta\in(0,\pi)$ there exists a constant $C_{a,r,\delta}>0$ such that
\begin{equation}\label{eq:br-bound}
\bigl|b_r^{(a)}(\xi)\bigr| \;\le\; C_{a,r,\delta}\,\frac{\log^r(2+|\xi|)}{1+|\xi|} \qquad (\forall\,\xi\in S_\delta).
\end{equation}
In addition, for $r=1$ we have the exact closed form (with $\Log$ denoting the principal logarithm on $\C\setminus(-\infty,0]$)
\begin{equation}\label{eq:b1-closed}
b_1^{(a)}(\xi) \;=\; \frac{1}{(2\pi i)^2}\sum_{k=2}^\infty a^k\,\frac{\Log(1-\xi)-\log k}{\xi-(k+1)} \qquad \bigl(\xi\in\C\setminus[1,\infty)\bigr).
\end{equation}
\end{proposition}

\begin{proof}
We induct on $r\ge 0$. For $r=0$, on any compact subset $K\subset\C\setminus\Z_{\ge 2}$, choosing $R>\sup_{\xi\in K}|\xi|$ ensures $|\xi-k|\ge k/2$ for all $k>2R$, so~\eqref{eq:b0-def} converges uniformly on~$K$ by the Weierstrass $M$-test and defines a meromorphic function on~$\C$ holomorphic on $\C\setminus[1,\infty)$. Moreover, \eqref{eq:law-of-cos} with $x=k\ge 2$ gives $|\xi-k|\ge\sin(\delta/2)(|\xi|+k)\ge\sin(\delta/2)(|\xi|+2)$ for all $\xi\in S_\delta$, yielding
\[
\bigl|b_0^{(a)}(\xi)\bigr| \;\le\; \frac{1}{2\pi\sin(\delta/2)}\sum_{k=2}^\infty\frac{a^k}{|\xi|+2} \;=\; \frac{a^2}{2\pi(1-a)\sin(\delta/2)}\,\frac{1}{|\xi|+2},
\]
proving~\eqref{eq:br-bound} for $r=0$. The same inequality with $x=k+r\ge r+2$ yields $|b_0^{(a)}(\xi-r)|\le C_{a,0,\delta}(1+|\xi|)^{-1}$ on $S_\delta$ for every $r\ge 1$.

Now let $r\ge 1$ and assume the claim holds for $b_0^{(a)},\dots,b_{r-1}^{(a)}$. Fix $j\in\{1,\dots,r\}$ and write $f:=b_{r-j}^{(a)}$, which obeys~\eqref{eq:br-bound} with exponent $m:=r-j\le r-1$. For any $\xi\in\C\setminus[j,\infty)$, we have $\arg(\xi-j)\in(0,2\pi)$. For any two ray angles $0<\theta_1<\theta_2<\arg(\xi-j)$, setting $\delta_*:=\min(\theta_1,2\pi-\theta_2)>0$ ensures that the closed sector $\{\theta_1\le\arg\zeta\le\theta_2\}$ lies inside $S_{\delta_*}$ and avoids $\zeta=\xi-j$. On the circular arc $|\zeta|=R$ between $\theta_1$ and $\theta_2$, the integrand satisfies $|f(\zeta)/(\xi-j-\zeta)|=O(R^{-2}\log^m R)$, so the arc integral is $O(R^{-1}\log^m R)\to 0$ as $R\to\infty$. By Cauchy's theorem, $(R_j f)(\xi)$ in~\eqref{eq:Rj-def} is independent of $\theta_0\in(0,\arg(\xi-j))$. Locally near any $\xi_0\in\C\setminus[j,\infty)$, fixing $\theta_0\in(0,\arg(\xi_0-j))$ permits differentiation under the integral sign by dominated convergence, proving that $R_j f$ is holomorphic on $\C\setminus[j,\infty)\supseteq\C\setminus[1,\infty)$.

To prove~\eqref{eq:br-bound} for $R_j f$, we may assume $\delta\in(0,\frac{\pi}{2}]$ (since $S_{\delta'}\subseteq S_\delta$ for $\delta'>\delta$). For every $\xi\in S_\delta$, subtracting $j>0$ shifts $\xi$ horizontally left: if $\arg\xi\in[\delta,\pi]$ then $\arg(\xi-j)\in[\delta,\pi]$, and if $\arg\xi\in(\pi,2\pi-\delta]$ then $\arg(\xi-j)\in(\pi,2\pi-\delta]$. Thus $\arg(\xi-j)\in[\delta,2\pi-\delta]$ for all $\xi\in S_\delta$, allowing the single fixed contour angle $\theta_0:=\delta/2\in(0,\delta)$. For every $\zeta=te^{i\delta/2}$ ($t>0$) and $\xi\in S_\delta$, the angular separation between $\xi-j$ and $\zeta$ lies in $[\delta/2,2\pi-\frac{3\delta}{2}]\subseteq[\delta/2,2\pi-\delta/2]$, so~\eqref{eq:law-of-cos} applied twice yields
\[
|\xi - j - t e^{i\delta/2}| \;\ge\; \sin(\delta/4)\bigl(|\xi-j|+t\bigr) \;\ge\; \sin(\delta/4)\sin(\delta/2)\bigl(|\xi|+j+t\bigr) \;\ge\; c_\delta(s+t),
\]
where $s:=|\xi|+1\ge 1$ and $c_\delta:=\sin(\delta/4)\sin(\delta/2)>0$. Substituting~\eqref{eq:br-bound} for $f$ on $S_{\delta/2}$ gives
\[
\bigl|(R_j f)(\xi)\bigr| \;\le\; \frac{C_{a,m,\delta/2}}{2\pi c_\delta}\int_0^\infty \frac{\log^m(2+t)}{(1+t)(s+t)}\dd t.
\]
Splitting the integral at $t=s$: on $[0,s]$ we use $(s+t)^{-1}\le s^{-1}$ and $(1+t)^{-1}\le 2(2+t)^{-1}$ to obtain
\[
\frac{1}{s}\int_0^s\frac{\log^m(2+t)}{1+t}\dd t
\;\le\; \frac{2}{s}\int_0^s\frac{\log^m(2+t)}{2+t}\dd t
\;=\; \frac{2}{(m+1)s}\Bigl(\log^{m+1}(2+s)-\log^{m+1}2\Bigr);
\]
on $[s,\infty)$ we substitute $t=su$ and use $\log(2+su)\le\log(2+s)+\log(1+u)$ to obtain
\[
\int_s^\infty\frac{\log^m(2+t)}{t^2}\dd t \;=\; \frac{1}{s}\int_1^\infty \frac{\log^m(2+su)}{u^2}\dd u \;\le\; \frac{C_m'\,\log^m(2+s)}{s}.
\]
Since $m+1=r-j+1\le r$ and $\log(2+s)=\log(3+|\xi|)\le 2\log(2+|\xi|)$, this establishes~\eqref{eq:br-bound} for $R_j b_{r-j}^{(a)}$ and hence for $b_r^{(a)}$.

Finally, for $r=1$ and $\xi\in(-\infty,0)$, take $\theta_0\in(0,\frac{\pi}{2})$. For $\zeta=te^{i\theta_0}$ ($t>0$) and $k\ge 2$, \eqref{eq:law-of-cos} gives $|\zeta-k|\ge\sin(\theta_0/2)(t+1)$ and $|\zeta-(\xi-1)|=|\zeta+(1-\xi)|\ge\sin(\theta_0/2)(t+1)$, so
\[
\sum_{k=2}^\infty\int_0^\infty\left|\frac{a^k}{(\zeta-k)(\xi-1-\zeta)}\right|\dd t
\;\le\; \frac{1}{\sin^2(\theta_0/2)}\sum_{k=2}^\infty a^k\int_0^\infty\frac{\dd t}{(t+1)^2} \;<\; \infty.
\]
Fubini's theorem therefore justifies interchanging summation and integration along $e^{i\theta_0}\R_{>0}$:
\[
(R_1 b_0^{(a)})(\xi) \;=\; \frac{1}{(2\pi i)^2}\sum_{k=2}^\infty \frac{a^k}{\xi-(k+1)}\int_0^{e^{i\theta_0}\infty}\left(\frac{1}{\zeta-k}-\frac{1}{\zeta-(\xi-1)}\right)\dd\zeta.
\]
As $\zeta=te^{i\theta_0}$ descends from $t=\infty$ to $t=0$, $\zeta-k$ stays in the upper half-plane (so $\arg(\zeta-k)\to+\pi$) while $\zeta-(\xi-1)=\zeta+(1-\xi)$ stays in the first quadrant (so $\arg(\zeta-(\xi-1))\to 0$). Thus the integral equals $\Log(1-\xi)-\log k-i\pi$. Adding $\frac{1}{2}b_0^{(a)}(\xi-1)=\frac{1}{(2\pi i)^2}\sum_{k\ge 2}\frac{i\pi\,a^k}{\xi-(k+1)}$ cancels the $-i\pi$ term identically on $(-\infty,0)$, and the Identity Theorem extends~\eqref{eq:b1-closed} to all $\xi\in\C\setminus[1,\infty)$.
\end{proof}

\subsection{Fixed-Ray Continuation and Strict Simple Resurgence on \texorpdfstring{$\Z_{\ge 1}$}{Z\_>=1}}

We next prove that \emph{no} squared logarithmic terms $(\log(\xi-m))^2$ can ever arise at any depth~$r$ on any sheet of the Riemann surface of~$b_r^{(a)}$.

\begin{proposition}[Endless Continuability and Strict Simple Resurgence]\label{prop:simple-res}
For every $r\ge 0$ and $a\in(0,1)$, the germ $b_r^{(a)}$ at $\xi=0$ admits endless analytic continuation along every continuous path in $\C\setminus\Z_{\ge 1}$. Moreover, along every such path~$\gamma$:
\begin{enumerate}
\item[\textup{(i)}] every singularity of $\operatorname{cont}_\gamma b_r^{(a)}$ lies inside $\Z_{\ge 1}$ (in particular, $\operatorname{cont}_\gamma b_r^{(a)}$ extends holomorphically across $\xi=0$ on \emph{every} sheet); and
\item[\textup{(ii)}] near every point $m\in\Z_{\ge 1}$, $\operatorname{cont}_\gamma b_r^{(a)}(\xi)$ has at most a simple singularity
\[
\operatorname{cont}_\gamma b_r^{(a)}(\xi) \;=\; \frac{c_{\gamma,m}}{2\pi i(\xi-m)} \;+\; \frac{g_{\gamma,m}(\xi-m)}{2\pi i}\,\log(\xi-m) \;+\; h_{\gamma,m}(\xi-m)
\]
with $c_{\gamma,m}\in\C$ and $g_{\gamma,m},h_{\gamma,m}$ holomorphic in a neighborhood of~$0$ (allowing $c_{\gamma,m}=0$ or $g_{\gamma,m}=0$).
\end{enumerate}
\end{proposition}

\begin{proof}
We induct on $r\ge 0$. For $r=0$, $b_0^{(a)}(\xi)=\frac{1}{2\pi i}\sum_{k\ge 2}\frac{a^k}{\xi-k}$ is single-valued meromorphic on~$\C$ with simple poles exclusively at $\Z_{\ge 2}$ (holomorphic at $\xi=0$ and $\xi=1$), so both~(i) and~(ii) hold trivially on every sheet.

Now let $r\ge 1$ and assume~(i)--(ii) hold for $b_0^{(a)},\dots,b_{r-1}^{(a)}$. The first term $\frac{1}{(r+1)!}b_0^{(a)}(\xi-r)$ is single-valued meromorphic on~$\C$ with simple poles exclusively at $\Z_{\ge r+2}\subseteq\Z_{\ge 3}$, satisfying~(i)--(ii). Fix $j\in\{1,\dots,r\}$ and write $f:=b_{r-j}^{(a)}$. Define the fixed-cut Cauchy integral along the positive imaginary axis $\Gamma_{\pi/2}:=i\R_{>0}$:
\begin{equation}\label{eq:H0-fixed}
H_0(\xi) \;:=\; \frac{1}{2\pi i}\int_{i\R_{>0}} \frac{f(\zeta)}{\xi - j - \zeta}\dd\zeta, \qquad \xi\in\C\setminus\bigl(j + i\R_{\ge 0}\bigr).
\end{equation}
By Proposition~\ref{prop:br-decay}, $f$ is holomorphic on $\C\setminus[1,\infty)$ (hence in an open neighborhood of $i\R_{\ge 0}$) and obeys $|f(it)|\le C(1+t)^{-1}\log^{r-j}(2+t)$, so $H_0$ is single-valued and holomorphic on $\C\setminus(j+i\R_{\ge 0})$. For every $\xi$ in the open disk $|\xi|<1$, we have $\operatorname{Re}(\xi-j)<0$ (since $j\ge 1$) and thus $\arg(\xi-j)\in(\frac{\pi}{2},\frac{3\pi}{2})$; taking $\theta_0=\frac{\pi}{2}$ in~\eqref{eq:Rj-def} shows that $(R_j f)(\xi)=H_0(\xi)$ identically on $|\xi|<1$. Continuing $R_j f$ from $\xi=0$ along any continuous path $\gamma:[0,1]\to\C\setminus\Z_{\ge 1}$ is therefore identical to continuing~$H_0$ along~$\gamma$.

Inspect the local behavior of~$H_0$ at its artificial cut $L_j:=j+i\R_{>0}$ and endpoint $\xi=j$:
\begin{itemize}
\item At every interior point $z_0=j+iy_0\in L_j$ ($y_0>0$), choose an open disk $D=D(z_0,\rho)\subset\C\setminus\Z_{\ge 1}$ with $0<\rho<\min(\frac{1}{2},y_0)$, so $D-j\subset\{\operatorname{Re}\zeta<\frac{1}{2}\}\subset\C\setminus[1,\infty)$ lies entirely inside the principal-sheet domain of~$f$. Writing $\xi=j+iy+x$ ($x\to 0^\pm$) reduces the real part of the singular kernel in~\eqref{eq:H0-fixed} to a Poisson kernel, giving the Sokhotski--Plemelj jump
\begin{equation}\label{eq:H0-jump}
H_0\bigl(j+iy+0\bigr) - H_0\bigl(j+iy-0\bigr) \;=\; f(iy) \qquad (|y-y_0|<\rho).
\end{equation}
By Morera's theorem, $H_0|_{D\cap\{\operatorname{Re}\xi<j\}}$ extends holomorphically across $D\cap L_j$ to a function $H_0^{\mathrm{L}}\in\OO(D)$ equal to $H_0(\xi)$ on $\operatorname{Re}\xi<j$ and $H_0(\xi)-f(\xi-j)$ on $\operatorname{Re}\xi>j$; symmetrically, $H_0|_{D\cap\{\operatorname{Re}\xi>j\}}$ extends to $H_0^{\mathrm{R}}\in\OO(D)$ equal to $H_0(\xi)+f(\xi-j)$ on $\operatorname{Re}\xi<j$ and $H_0(\xi)$ on $\operatorname{Re}\xi>j$.
\item Near the endpoint $\xi=j$, splitting~\eqref{eq:H0-fixed} into $\int_0^{i/2}+\int_{i/2}^{i\infty}$ (with the tail holomorphic near $\xi=j$) and writing $f(\zeta)=f(\xi-j)+(f(\zeta)-f(\xi-j))$ yields
\begin{equation}\label{eq:H0-endpoint}
H_0(\xi) \;=\; \frac{f(\xi-j)}{2\pi i}\,\log(\xi-j) + g_0(\xi),
\end{equation}
where $g_0$ is holomorphic near $\xi=j$ and $\log(\xi-j)$ has its cut along $j+i\R_{\ge 0}$ (with $\arg(\xi-j)\in(-\frac{3\pi}{2},\frac{\pi}{2})$). Because $f(\xi-j)$ is holomorphic at $\xi=j$ ($f$ is holomorphic on $|\zeta|<1$), \eqref{eq:H0-endpoint} has at most a simple logarithmic singularity at $\xi=j$ (removable if the germ of~$f$ at~$0$ vanishes identically).
\end{itemize}

Now let $\gamma:[0,1]\to\C\setminus\Z_{\ge 1}$ be an \emph{arbitrary} continuous path with $\gamma(0)=0$. Fix an initial open disk $D_1:=D(0,\rho_1)$ with $0<\rho_1<1$ (which avoids $j+i\R_{\ge 0}$ since $j\ge 1$), and choose $s_1\in(0,1]$ so that $\gamma([0,s_1])\subseteq D_1$. For each $t\in[s_1,1]$, choose an open disk $D(t)\subset\C\setminus\Z_{\ge 1}$ centered at $\gamma(t)$ as follows: if $\gamma(t)\notin L_j$, require $D(t)\cap(j+i\R_{\ge 0})=\emptyset$; if $\gamma(t)=j+iy_t\in L_j$ ($y_t>0$), require $D(t)=D(\gamma(t),\rho_t)$ with $0<\rho_t<\min(\frac{1}{2},y_t)$. By compactness of $[s_1,1]$ and Lebesgue's number lemma, there is a partition $0=s_0<s_1<s_2<\dots<s_M=1$ and disks $D_2,\dots,D_M$ from the cover $\{D(t):t\in[s_1,1]\}$ such that $\gamma([s_{\nu-1},s_\nu])\subseteq D_\nu$ for every $1\le\nu\le M$. Observe that for every~$\nu$, since $D_\nu\subset\C\setminus\Z_{\ge 1}$ and $j\ge 1$, the shifted open disk $D_\nu-j$ lies strictly inside $\C\setminus\Z_{\ge 1}$; hence by the induction hypothesis on~$f$, every branch of~$f$ continues analytically across the simply connected disk $D_\nu-j$ to a single-valued holomorphic function on $D_\nu-j$.

We construct holomorphic continuations $G_\nu\in\OO(D_\nu)$ along $\gamma|_{[0,s_\nu]}$ inductively for $\nu=1,\dots,M$ of the form
\begin{equation}\label{eq:cont-decomp}
G_\nu(\xi) \;=\; H_\nu(\xi) \;+\; \sum_{\mu=1}^{N_\nu} \sigma_\mu\,F_\mu(\xi-j) \qquad (\xi\in D_\nu),
\end{equation}
where $H_\nu\in\{H_0|_{D_\nu}, H_0^{\mathrm{L}}|_{D_\nu}, H_0^{\mathrm{R}}|_{D_\nu}\}$, each $\sigma_\mu\in\{\pm 1\}$, and each $F_\mu\in\OO(D_\nu-j)$ is the analytic continuation of the principal germ of~$f$ along some path in $\C\setminus\Z_{\ge 1}$. For $\nu=1$, take $G_1=H_0|_{D_1}$ ($N_1=0$). Given $G_\nu$ on $D_\nu$, the overlap $D_\nu\cap D_{\nu+1}$ is open and nonempty (containing $\gamma(s_\nu)$), so we may choose a nonempty open disk $U_\nu\subset D_\nu\cap D_{\nu+1}$ lying entirely inside one of the two open half-planes $\{\operatorname{Re}\xi<j\}$ or $\{\operatorname{Re}\xi>j\}$. On $U_\nu$, either $H_\nu=H_0$ (in which case we set $\delta_\nu:=0$ and omit the extra term below), or $D_\nu$ meets~$L_j$ (so $U_\nu-j\subset D_\nu-j\subset\C\setminus[1,\infty)$ lies inside the principal-sheet domain of~$f$) and $H_\nu=H_0+\delta_\nu f(\xi-j)$ for $\delta_\nu\in\{\pm 1\}$. Define $H_{\nu+1}\in\OO(D_{\nu+1})$ to be $H_0|_{D_{\nu+1}}$ if $D_{\nu+1}\cap L_j=\emptyset$, or $H_0^{\mathrm{L}}|_{D_{\nu+1}}$ if $U_\nu\subset\{\operatorname{Re}\xi<j\}$, or $H_0^{\mathrm{R}}|_{D_{\nu+1}}$ if $U_\nu\subset\{\operatorname{Re}\xi>j\}$. Then $H_{\nu+1}=H_0$ on~$U_\nu$, so on $U_\nu$ we have
\[
G_\nu(\xi) \;=\; H_{\nu+1}(\xi) \;+\; \mathbf{1}_{\delta_\nu\ne 0}\,\delta_\nu f(\xi-j) \;+\; \sum_{\mu=1}^{N_\nu}\sigma_\mu F_\mu(\xi-j).
\]
Continuing the principal germ of~$f$ (when $\delta_\nu\ne 0$) and each $F_\mu$ from $U_\nu-j$ across the simply connected disk $D_{\nu+1}-j\subset\C\setminus\Z_{\ge 1}$ extends the right-hand side holomorphically to $G_{\nu+1}\in\OO(D_{\nu+1})$ of the exact form~\eqref{eq:cont-decomp}. Because $G_{\nu+1}=G_\nu$ on the nonempty open set $U_\nu\subset D_\nu\cap D_{\nu+1}$, they agree on all of $D_\nu\cap D_{\nu+1}$, completing the analytic continuation along~$\gamma$ (even if $\gamma$ is tangent to, travels along, or terminates on~$L_j$).

Inspecting~\eqref{eq:cont-decomp}:
\begin{itemize}
\item Every point $\xi\notin\Z_{\ge 1}$ (including $\xi=0$) has a neighborhood on which the continuation~\eqref{eq:cont-decomp} is holomorphic, proving~(i).
\item To examine any $m\in\Z_{\ge 1}$, extend $\gamma$ by a path in $\C\setminus\Z_{\ge 1}$ entering a sufficiently small punctured disk $D^*(m,\varepsilon)$ ($0<\varepsilon<\frac{1}{2}$), repeat the disk-chain construction above, and reindex the terminal decomposition~\eqref{eq:cont-decomp} on a disk inside $D^*(m,\varepsilon)\setminus L_j$ as $G_{\widetilde{M}}(\xi)=H_{\widetilde{M}}(\xi)+\sum_{\mu=1}^{\widetilde{N}}\sigma_\mu F_\mu(\xi-j)$. For $m=j$, on a slit sector of $D^*(j,\varepsilon)\setminus L_j$, the leading term $H_{\widetilde{M}}$ equals $H_0$ (up to adding at most $\pm f(\xi-j)$ on crossing $L_j$), and every shifted branch $F_\mu(\xi-j)$ is holomorphic at $\xi=j$ because $\xi-j=0\notin\Z_{\ge 1}$ on every sheet of~$f$ by induction hypothesis~(i); hence the only singular part at $\xi=j$ is the simple logarithmic term~\eqref{eq:H0-endpoint}. For $m\ne j$, choosing $\varepsilon$ so that $D(m,\varepsilon)$ avoids $L_j$, $H_{\widetilde{M}}=H_0$ is holomorphic on $D(m,\varepsilon)$, while each $F_\mu(\xi-j)$ is holomorphic at~$m$ if $m<j$ and has at most a simple singularity at $\xi-j=m-j\in\Z_{\ge 1}$ by induction hypothesis~(ii) if $m>j$.
\end{itemize}
Thus $R_j b_{r-j}^{(a)}$, and hence $b_r^{(a)}$, satisfies both~(i) and~(ii), completing the induction.
\end{proof}

\subsection{Exact Lateral Laplace--Stokes Identity}

\begin{proof}[Proof of Theorem~\ref{thm:all-depth}(a)]
The analytic regularity, decay, and simple resurgence of $b_r^{(a)}$ are Propositions~\ref{prop:br-decay} and~\ref{prop:simple-res}. Fix $\beta\in(0,\frac{\pi}{2})$, let $\gamma_\pm:=e^{\pm i\beta}\R_{>0}$, and set $f_r^{\pm(a)}(u):=\int_{\gamma_\pm} e^{-u\xi} b_r^{(a)}(\xi)\dd\xi$, which converges absolutely and holomorphically on $\Sigma_\beta=\{|\arg u|<\frac{\pi}{2}-\beta\}$ by~\eqref{eq:br-bound}. By analytic continuation it suffices to prove~\eqref{eq:laplace-stokes-intro} for real $u>0$.

First, for $b_0^{(a)}(\xi-r)=\frac{1}{2\pi i}\sum_{k\ge 2}\frac{a^k}{\xi-(k+r)}$ ($r\ge 0$), every pole $\xi=k+r\in\Z_{\ge 2}$ lies strictly inside the wedge $\{|\arg\xi|<\beta\}$. On the circular arc $|\xi|=R_N:=N+\frac{1}{2}$ ($|\arg\xi|\le\beta$), we have $|R_N e^{i\theta}-(k+r)|\ge\frac{1}{2}$ for all $k\ge 2$, so $|b_0^{(a)}(R_N e^{i\theta}-r)|\le\frac{a^2}{\pi(1-a)}=O(1)$ uniformly in~$N$ and $\theta$, and the arc integral is $O(R_N e^{-u R_N\cos\beta})\to 0$ as $N\to\infty$. Closing $\gamma_--\gamma_+$ counterclockwise along $|\xi|=R_N$ and applying Cauchy's Residue Theorem yields
\begin{equation}\label{eq:b0-jump}
\Bigl(\int_{\gamma_-}-\int_{\gamma_+}\Bigr) e^{-u\xi} b_0^{(a)}(\xi-r)\dd\xi \;=\; \sum_{k=2}^\infty a^k e^{-(k+r)u} \qquad (u>0).
\end{equation}
Next, fix $1\le j\le r$ and $f:=b_{r-j}^{(a)}$, and pick the auxiliary ray $\Gamma_+:=e^{i\theta_0}\R_{>0}$ with $\theta_0:=\beta/2\in(0,\beta)$. As verified in the proof of Proposition~\ref{prop:br-decay}, every $\xi\in\gamma_+$ satisfies $\arg(\xi-j)\in(\beta,\pi)$ and every $\xi\in\gamma_-$ satisfies $\arg(\xi-j)\in(\pi,2\pi-\beta)$, so $\theta_0\in(0,\arg(\xi-j))$ holds \emph{simultaneously} for all $\xi\in\gamma_+\cup\gamma_-$. Moreover, for all $\xi\in\gamma_\pm$ and $\zeta=te^{i\theta_0}\in\Gamma_+$, the perpendicular separation between $j+\Gamma_+$ and $\gamma_\pm$ yields $|\xi-j-\zeta|\ge c_0(1+t)$ with $c_0=\sin(\beta/2)>0$. Hence
\[
\int_{\gamma_\pm}\int_{\Gamma_+} \left|\frac{e^{-u\xi} f(\zeta)}{\xi-j-\zeta}\right||\dd\zeta|\,|\dd\xi|
\;\le\; \frac{C_{a,r-j,\theta_0}}{c_0}\left(\int_0^\infty e^{-u s\cos\beta}\dd s\right)\left(\int_0^\infty\frac{\log^{r-j}(2+t)}{(1+t)^2}\dd t\right) \;<\; \infty,
\]
justifying Fubini's theorem absolutely:
\[
\Bigl(\int_{\gamma_-}-\int_{\gamma_+}\Bigr) e^{-u\xi}(R_j f)(\xi)\dd\xi
\;=\; \int_{\Gamma_+} f(\zeta)\left[\frac{1}{2\pi i}\Bigl(\int_{\gamma_-}-\int_{\gamma_+}\Bigr)\frac{e^{-u\xi}}{\xi-(j+\zeta)}\dd\xi\right]\dd\zeta.
\]
For every $\zeta\in\Gamma_+$, we have $\arg(j+\zeta)\in(0,\theta_0)\subset(-\beta,\beta)$, so the simple pole $\xi=j+\zeta$ lies strictly inside the wedge enclosed counterclockwise by $\gamma_--\gamma_+$. Closing the contour at infinity (where $|e^{-u\xi}|\le e^{-u|\xi|\cos\beta}$) evaluates the bracketed integral to $e^{-u(j+\zeta)}$ identically. By Cauchy's theorem (rotating $\Gamma_+$ to $\gamma_+$ inside $S_{\theta_0}$, justified by $e^{-u\zeta}f(\zeta)$ decay on $\arg\zeta\in[\theta_0,\beta]$), we obtain
\begin{equation}\label{eq:Rj-jump}
\Bigl(\int_{\gamma_-}-\int_{\gamma_+}\Bigr) e^{-u\xi}(R_j b_{r-j}^{(a)})(\xi)\dd\xi \;=\; e^{-ju}\int_{\Gamma_+} e^{-u\zeta} b_{r-j}^{(a)}(\zeta)\dd\zeta \;=\; e^{-ju} f_{r-j}^{+(a)}(u).
\end{equation}
Combining~\eqref{eq:b0-jump} and~\eqref{eq:Rj-jump} inside~\eqref{eq:br-rec} yields~\eqref{eq:laplace-stokes-intro} for all $u>0$, and hence on~$\Sigma_\beta$.
\end{proof}

\subsection{Elementary Differential-Field Realization Without Black Boxes}

\begin{proof}[Proof of Theorem~\ref{thm:all-depth}(b)]
Let $\FF\subseteq\C((u^{-1}))$ be the differential subfield generated over $\C(u)$ by $\{F_r^{(a)}:r\ge 0,\,a\in(0,1)\}$, and form $\K:=\FF((E))$ with $\partial_u(\sum_{m\ge m_0} g_m E^m):=\sum_{m\ge m_0}(\partial_u g_m - m g_m)E^m$. We first check $\ker(\partial_u|_{\K})=\C$: if $\partial_u(\sum_{m\ge m_0} g_m E^m)=0$, then $\partial_u g_m = m g_m$ in $\C((u^{-1}))$ for every~$m$. For $m\ne 0$, any nonzero $g_m\in\C((u^{-1}))$ has $u^{-1}$-valuation $v(\partial_u g_m)>v(g_m)=v(m g_m)$, forcing $g_m=0$; for $m=0$, $\partial_u g_0=0$ in $\C((u^{-1}))$ forces $g_0\in\C$.

Let $\mathcal{R}_0:=\C(u)\{F_r^{(a)}:r\ge 0,\,a\in(0,1)\}\subseteq\FF$, and define the formal target values in $\FF[[E]]$:
\begin{equation}\label{eq:S0-gen}
\widetilde{F}_r^{(a)} \;:=\; F_r^{(a)} \;+\; \sum_{j=1}^r \frac{E^j}{j!}\,F_{r-j}^{(a)} \;+\; \frac{1}{(r+1)!}\sum_{k=2}^\infty a^k E^{k+r} \;\in\; \FF[[E]].
\end{equation}
We claim that every polynomial differential relation over $\C(u)$ among finitely many generators $F_{r_1}^{(a_1)},\dots,F_{r_M}^{(a_M)}$ in $\C((u^{-1}))$ is preserved under substituting $F_{r_\alpha}^{(a_\alpha)}\mapsto\widetilde{F}_{r_\alpha}^{(a_\alpha)}$ in $\FF[[E]]$. Clearing all $\C(u)$-denominators and multiplying by a suitable negative power of~$u$, any such relation takes the form $P(u^{-1},J_n F)=0$ with $F=(F_{r_1}^{(a_1)},\dots,F_{r_M}^{(a_M)})$ and $P\in\C[u^{-1}][X_{\alpha,j}]$.

Consider the unital formal Borel isomorphism $\BB:\C[[u^{-1}]]\xrightarrow{\sim}\C\delta_0\oplus\C[[\xi]]$, defined by $\alpha+\sum_{m\ge 0} c_m u^{-(m+1)}\mapsto\alpha\delta_0+\sum_{m\ge 0}\frac{c_m}{m!}\xi^m$, which turns formal multiplication into unital convolution ($\delta_0*g=g$, $(f*g)(\xi)=\int_0^\xi f(\eta)g(\xi-\eta)\dd\eta$) and intertwines $\partial_u$ with multiplication by $-\xi$ under the convention $(-\xi)\cdot\delta_0:=0$. Because $\C\setminus[1,\infty)$ is star-shaped from~$0$ and every generator $(-\xi)^j b_r^{(a)}(\xi)$ is holomorphic on $\C\setminus[1,\infty)$ with polynomial-logarithmic growth $|g(\xi)|\le C_\delta(1+|\xi|)^{N_g}$ on every closed sector $S_\delta$ (Proposition~\ref{prop:br-decay}), induction on convolutions via $(f*g)(\xi)=\int_0^1 \xi\,f(t\xi)g((1-t)\xi)\dd t$ shows that every element $\alpha\delta_0+G$ of the unital convolution algebra $\mathcal{A}$ generated by $\delta_0$, $\BB(u^{-1})=1$, and $\{(-\xi)^j b_r^{(a)}(\xi)\}$ has $G$ holomorphic on $\C\setminus[1,\infty)$ with polynomial growth $|G(\xi)|\le C_{G,\delta}(1+|\xi|)^{N_G}$ on every $S_\delta$.

Applying $\BB$ to $P(u^{-1},J_n F)=0$ produces $\alpha_P\delta_0+G_P\in\mathcal{A}$ with $\alpha_P=0$ and $G_P(\xi)\equiv 0$ on $|\xi|<1$; by the Identity Theorem on the connected domain $\C\setminus[1,\infty)$, $G_P\equiv 0$ identically on $\C\setminus[1,\infty)$. Fixing $\beta\in(0,\frac{\pi}{2})$ and taking Laplace transforms along both $\gamma_+$ and $\gamma_-$ (which convert convolution into pointwise multiplication and $-\xi$ into $\partial_u$ by Fubini's theorem for $u>0$), we obtain
\[
P\bigl(u^{-1},\, J_n f^+(u)\bigr) \;=\; 0 \qquad\text{and}\qquad P\bigl(u^{-1},\, J_n f^-(u)\bigr) \;=\; 0 \qquad (\forall\,u>0).
\]
Substitute the exact analytic identity~\eqref{eq:laplace-stokes-intro} into $P(u^{-1},J_n f^-(u))=0$. For real $u\ge 1$, each of the finitely many analytic jets $\partial_u^j f_s^{+(a_\alpha)}(u)=\int_{\gamma_+}e^{-u\xi}(-\xi)^j b_s^{(a_\alpha)}(\xi)\dd\xi$ ($0\le j\le n$, $0\le s\le r_\alpha$) is uniformly bounded on $u\ge 1$ by~\eqref{eq:br-bound}. Set $a_{\max}:=\max_\alpha a_\alpha\in(0,1)$ and fix $\rho\in(a_{\max},1)$. Since $\partial_u^j(a_\alpha^k e^{-(k+r)u})=(-(k+r))^j a_\alpha^k e^{-(k+r)u}$ and $(k+r)^j a_\alpha^k\le M_j\rho^{k+r}$, each $\partial_u^j f_{r_\alpha}^{-(a_\alpha)}(u)=\sum_{m=0}^\infty c_{\alpha,j,m}(u)e^{-mu}$ converges absolutely for $u\ge 1$ with $|c_{\alpha,j,m}(u)|\le M_0\rho^m$ uniformly for $u\ge 1$. Expanding the finite polynomial~$P$ yields an absolutely convergent exponential series
\begin{equation}\label{eq:peel-S0}
\sum_{m=0}^\infty \Phi_m(u)\,e^{-mu} \;=\; 0 \qquad (\forall\,u\ge 1),
\end{equation}
where each $\Phi_m(u)$ is a finite polynomial in $u^{-1}$ and $\{J_n f_s^{+(a_\alpha)}(u)\}$ satisfying the uniform Cauchy-product bound $|\Phi_m(u)|\le M'(m+1)^D\rho^m$ ($u\ge 1$). Moreover, $\Phi_m(u)=\alpha_m+\int_{\gamma_+}e^{-u\xi}G_m(\xi)\dd\xi$ with $\alpha_m\delta_0+G_m\in\mathcal{A}$ matching the Borel transform of the $E^m$-coefficient $\widehat{\Phi}_m(u)\in\FF\subseteq\C((u^{-1}))$ of $P(u^{-1},J_n\widetilde{F})$. Because $G_m$ is holomorphic on $|\xi|<1$ with polynomial growth on $\gamma_+$, splitting $\int_{\gamma_+}$ at $|\xi|=\frac{1}{2}$ (using the degree-$N$ Taylor remainder $O(|\xi|^{N+1})$ on $|\xi|\le\frac{1}{2}$ and the exponential tail $O(e^{-\frac{u}{2}\cos\beta})$ on $|\xi|\ge\frac{1}{2}$) yields Watson's asymptotic expansion $\Phi_m(u)\sim\widehat{\Phi}_m(u)$ in $\C[[u^{-1}]]$ as $u\to+\infty$.

We prove by induction on $m_0\ge 0$ that $\widehat{\Phi}_{m_0}=0$ in $\C((u^{-1}))$ and $\Phi_{m_0}\equiv 0$ on $u\ge 1$. Assuming $\Phi_0\equiv\dots\equiv\Phi_{m_0-1}\equiv 0$, dividing~\eqref{eq:peel-S0} by $e^{-m_0 u}$ gives
\[
\bigl|\Phi_{m_0}(u)\bigr| \;\le\; \sum_{m=m_0+1}^\infty M'(m+1)^D\rho^m e^{-(m-m_0)u} \;=\; O(e^{-u}) \qquad (u\to+\infty).
\]
Because $\Phi_{m_0}(u)\sim\widehat{\Phi}_{m_0}(u)$ in $\C[[u^{-1}]]$ as $u\to+\infty$ and $e^{-u}=o(u^{-N})$ for every $N\ge 0$, every coefficient of $\widehat{\Phi}_{m_0}$ vanishes: $\widehat{\Phi}_{m_0}=0$ in $\C((u^{-1}))$. Applying $\BB$ to this polynomial relation in $\{u^{-1}, J_n F_s^{(a_\alpha)}\}$ gives $\alpha_{m_0}=0$ and $G_{m_0}\equiv 0$ on $|\xi|<1$, hence identically on $\C\setminus[1,\infty)$, so $\Phi_{m_0}(u)\equiv 0$ for all $u\ge 1$, closing the induction. Thus $\widehat{\Phi}_m=0$ for every $m\ge 0$, proving $P(u^{-1},J_n\widetilde{F})=0$ in $\FF[[E]]$.

Therefore $F_r^{(a)}\mapsto\widetilde{F}_r^{(a)}$ defines a $\partial_u$-commuting $\C(u)$-algebra homomorphism $\mathfrak{S}_0:\mathcal{R}_0\to\FF[[E]]$. Because $\mathfrak{S}_0(x)\equiv x\pmod{E}$ for every $x\in\mathcal{R}_0$, $\mathfrak{S}_0(g)$ is a unit in $\FF[[E]]$ whenever $g\in\mathcal{R}_0\setminus\{0\}$, so $\mathfrak{S}_0$ extends uniquely to a $\partial_u$-commuting $\C(u)$-field embedding $\mathfrak{S}_0:\FF\hookrightarrow\FF[[E]]$. Since any $\C(u)$-algebra endomorphism of $\FF[[E]]$ fixing~$E$ preserves every ideal $E^r\FF[[E]]$ (and is therefore $E$-adically continuous), $\mathfrak{S}_0$ extends uniquely (coefficientwise, with $\mathfrak{S}_0(E):=E$) to a $\partial_u$-commuting $\C(u)$-algebra endomorphism $\mathfrak{S}_0:\FF[[E]]\to\FF[[E]]$ satisfying $\mathfrak{S}_0(E)=E$ and $(\mathfrak{S}_0-\mathrm{Id})(\FF[[E]])\subseteq E\,\FF[[E]]$.

By Lemma~\ref{lem:eadic-log}, $\mathfrak{S}_0$ is automatically an automorphism of $\FF[[E]]$ (with inverse $\sum_{k\ge 0}(\mathrm{Id}-\mathfrak{S}_0)^k$), and $D:=\log(\mathfrak{S}_0):\FF[[E]]\to E\,\FF[[E]]$ is an exact $\partial_u$-commuting $\C(u)$-derivation with $D(E)=0$. Restricting $D$ to $\FF$ and decomposing by powers of~$E$ writes $D(x)=\sum_{m=1}^\infty \Delta_m(x)E^m$ with $\Delta_m:\FF\to\FF$. Matching $E^m$-coefficients in $D(xy)=D(x)y+xD(y)$ and $D(\partial_u x)=\partial_u(D(x))$ shows that every $\Delta_m$ is a $\C(u)$-derivation of $\FF$ satisfying $\Delta_m(\partial_u x)=(\partial_u-m)\Delta_m(x)$. Setting
\[
\dot{\Delta}_m\Biggl(\sum_{r\ge r_0} g_r E^r\Biggr) \;:=\; \sum_{r\ge r_0} \Delta_m(g_r)\,E^{r+m}
\]
on $\K=\FF((E))$ therefore defines an exact $\partial_u$-commuting $\C(u)$-derivation $\dot{\Delta}_m\in\Der_{\C(u)}^{\mathrm{comm}}(\K)$ for every $m\ge 1$ (with $\dot{\Delta}_m(E)=0$). (Throughout this paper, the dotted directional alien derivations~$\dot{\Delta}_m$ are defined by this positive $E$-homogeneous decomposition of $\log(\mathfrak{S}_0)$.)

To compute $D(F_r^{(a)})$ without assuming any linear independence among the generators, set $A_a(E):=\sum_{k=2}^\infty a^k E^k\in E^2\C[[E]]$ and define for each $r\ge 0$ the polynomial in an auxiliary indeterminate~$t$:
\[
P_r(t) \;:=\; \sum_{j=0}^r \frac{t^j E^j}{j!}\,F_{r-j}^{(a)} \;+\; \frac{t^{r+1} E^r}{(r+1)!}\,A_a(E) \;\in\; \FF[[E]][t].
\]
Applying $\mathfrak{S}_0$ directly via~\eqref{eq:S0-gen} and collecting coefficients by the binomial theorem yields
\begin{align*}
\mathfrak{S}_0\bigl(P_r(t)\bigr)
&\;=\; \sum_{j=0}^r \frac{t^j E^j}{j!}\left(\sum_{\ell=0}^{r-j}\frac{E^\ell}{\ell!}\,F_{r-j-\ell}^{(a)} + \frac{E^{r-j}}{(r-j+1)!}\,A_a(E)\right) + \frac{t^{r+1} E^r}{(r+1)!}\,A_a(E)\\
&\;=\; \sum_{m=0}^r \frac{(t+1)^m E^m}{m!}\,F_{r-m}^{(a)} \;+\; \frac{(t+1)^{r+1} E^r}{(r+1)!}\,A_a(E) \;=\; P_r(t+1).
\end{align*}
Since $P_r(0)=F_r^{(a)}$, induction on $N\ge 0$ gives $\mathfrak{S}_0^N(F_r^{(a)})=P_r(N)$ for all integers $N\ge 0$. On the other hand, modulo every $E^{M+1}$, both $\exp(tD)(F_r^{(a)})$ and $P_r(t)$ are polynomials in~$t$ over the $\Q$-algebra $\FF[[E]]/(E^{M+1})$ that agree at every $t=N\in\Z_{\ge 0}$ (since $\exp(ND)=\mathfrak{S}_0^N$ by Lemma~\ref{lem:eadic-log}(b)). Hence they agree identically as polynomials in~$t$ modulo every $E^{M+1}$. Extracting the $t^1$-coefficient gives $D(F_r^{(a)})=E F_{r-1}^{(a)}$ for $r\ge 1$ and $D(F_0^{(a)})=A_a(E)=\sum_{k=2}^\infty a^k E^k$. Matching powers of~$E$ yields~\eqref{eq:alien-table-intro}.
\end{proof}

\subsection{Strict Depth-\texorpdfstring{$d$}{d} Collapse, Hall Commutators, and Continuum Joint Independence}

\begin{proof}[Proof of Theorem~\ref{thm:all-depth}(c)--(d)]
For~(c), fix $d\ge 2$ and $a\in(0,1)$. Note first that every $F_r^{(a)}$ is nonzero, because $D^{r+1}(F_r^{(a)})=\sum_{k\ge 2}a^k E^{k+r}\ne 0$. At depth~$1$, \eqref{eq:alien-table-intro} gives $\dot{\Delta}_1(F_{d-1}^{(a)})=E F_{d-2}^{(a)}\ne 0$ and $\dot{\Delta}_m(F_{d-1}^{(a)})=0$ for all $m\ge 2$, so $\dim_\C(\Lie_{\le 1}(\mathcal{D})\cdot F_{d-1}^{(a)})=1$.

Now let $2\le\ell\le d-1$, and consider any associative word $\dot{\Delta}_{m_1}\cdots\dot{\Delta}_{m_\ell}$ of length~$\ell$ applied to $F_{d-1}^{(a)}$. Reading from right to left, after applying $s$ copies of $\dot{\Delta}_1$ ($0\le s<\ell\le d-1$) we obtain $E^s F_{d-1-s}^{(a)}$ with $d-1-s\ge 1$, which is annihilated by every $\dot{\Delta}_m$ with $m\ge 2$ by~\eqref{eq:alien-table-intro}. Thus $\dot{\Delta}_{m_1}\cdots\dot{\Delta}_{m_\ell}(F_{d-1}^{(a)})=0$ unless $m_1=m_2=\dots=m_\ell=1$. Now let $W$ be any Lie monomial of length~$\ell\ge 2$ in $\mathcal{D}$ (with arbitrary binary bracketing), viewed as the evaluation of a free Lie polynomial $\widehat{W}(X_1,X_2,\dots)$ of homogeneous degree $\ell\ge 2$. Since every associative term other than $X_1^\ell$ vanishes on $F_{d-1}^{(a)}$, we have $W(F_{d-1}^{(a)})=c_{\widehat{W}}\,\dot{\Delta}_1^\ell(F_{d-1}^{(a)})$, where $c_{\widehat{W}} X_1^\ell=\widehat{W}(X_1,0,0,\dots)$. However, specializing $X_m\mapsto 0$ for all $m\ge 2$ maps any Lie bracket of length $\ell\ge 2$ into the abelian Lie algebra generated by the single variable~$X_1$, forcing $c_{\widehat{W}}=0$ identically. Hence $W(F_{d-1}^{(a)})=0$ for every Lie word of length $2\le\ell\le d-1$, proving~\eqref{eq:depth-collapse-intro}.

At exact depth~$d$, consider the left-normed repeated commutator $C_{k,d}$ defined by $C_{k,1}:=\dot{\Delta}_k$ and $C_{k,r+1}:=[C_{k,r},\dot{\Delta}_1]$. By induction on~$r$,
\[
C_{k,r} \;=\; \sum_{j=0}^{r-1} (-1)^j \binom{r-1}{j}\,\dot{\Delta}_1^j\,\dot{\Delta}_k\,\dot{\Delta}_1^{r-1-j}.
\]
Applying $C_{k,d}$ ($k\ge 2$) to $F_{d-1}^{(a)}$: for every $j\ge 1$, we have $d-1-j\le d-2$, so $\dot{\Delta}_1^{d-1-j}(F_{d-1}^{(a)})=E^{d-1-j}F_j^{(a)}$ with $j\ge 1$, which is killed by $\dot{\Delta}_k$. Only the $j=0$ term survives, giving
\[
C_{k,d}\bigl(F_{d-1}^{(a)}\bigr) \;=\; \dot{\Delta}_k\bigl(\dot{\Delta}_1^{d-1}(F_{d-1}^{(a)})\bigr) \;=\; \dot{\Delta}_k\bigl(E^{d-1}F_0^{(a)}\bigr) \;=\; a^k E^{k+d-1} \qquad (\forall\,k\ge 2),
\]
proving~\eqref{eq:hall-comm-intro}. For any $N\ge 1$, the Wronskian of $v_k:=a^k E^{k+d-1}$ ($k=2,\dots,N+1$) factors into a nonvanishing Vandermonde determinant at the distinct nodes $-(k+d-1)$:
\[
\Wr_u(v_2,\dots,v_{N+1}) \;=\; \Biggl(\prod_{k=2}^{N+1} a^k E^{k+d-1}\Biggr)\prod_{2\le p<q\le N+1}\bigl(-(q-p)\bigr) \;\ne\; 0,
\]
so $\dim_\C(\Lie_{\le d}(\mathcal{D})\cdot F_{d-1}^{(a)})=\infty$.

For~(d), let $(a_1,d_1),\dots,(a_M,d_M)\in(0,1)\times\Z_{\ge 1}$ be any finite set of pairwise distinct pairs, and write $Y_\alpha:=F_{d_\alpha-1}^{(a_\alpha)}\in\FF$. Suppose for contradiction that $(Y_1,\dots,Y_M)$ satisfies a nonzero polynomial differential relation over $\C(u)$. Choose $P\in\C(u)[X_{\alpha,j}:1\le\alpha\le M,\,0\le j\le n]\setminus\{0\}$ of \emph{minimal total degree} with $P(J_n Y_1,\dots,J_n Y_M)=0$, and set $A_{\alpha,j}:=(\partial_{X_{\alpha,j}}P)(J_n Y)\in\FF$. By minimality of $\deg(P)$ and $\operatorname{char}(\C(u))=0$, not all $A_{\alpha,j}$ vanish. Define the minimal active depth
\[
d_{\min} \;:=\; \min\bigl\{d_\alpha : 1\le\alpha\le M,\;\exists\,j\in\{0,\dots,n\},\;A_{\alpha,j}\ne 0\bigr\} \;\ge\; 1.
\]
For every integer $k\ge 2$, the derivation $C_{k,d_{\min}}\in\Der_{\C(u)}^{\mathrm{comm}}(\K)$ (with $C_{k,1}=\dot{\Delta}_k$ when $d_{\min}=1$) acts on every $Y_\alpha$ by:
\begin{itemize}
\item if $d_\alpha>d_{\min}$: $C_{k,d_{\min}}(Y_\alpha)=0$ (by~\eqref{eq:alien-table-intro} if $d_{\min}=1$, and by part~(c) since $2\le d_{\min}<d_\alpha$ if $d_{\min}\ge 2$);
\item if $d_\alpha=d_{\min}$: $C_{k,d_{\min}}(Y_\alpha)=a_\alpha^k E^{k+d_{\min}-1}$ (by~\eqref{eq:alien-table-intro} for $d_{\min}=1$ and~\eqref{eq:hall-comm-intro} for $d_{\min}\ge 2$);
\item if $d_\alpha<d_{\min}$: $A_{\alpha,j}=0$ for all~$j$ by definition of $d_{\min}$.
\end{itemize}
Applying $C_{k,d_{\min}}$ to $P(J_n Y)=0$ via the chain rule and $[C_{k,d_{\min}},\partial_u]=0$, using $\partial_u^j(E^{k+d_{\min}-1})=(-(k+d_{\min}-1))^j E^{k+d_{\min}-1}$, and dividing by $E^{k+d_{\min}-1}\ne 0$ gives
\[
\sum_{\alpha:\,d_\alpha=d_{\min}} a_\alpha^k \left(\sum_{j=0}^n A_{\alpha,j}\,\bigl(-(k+d_{\min}-1)\bigr)^j\right) \;=\; 0 \qquad (\forall\,k\ge 2).
\]
Because the pairs $(a_\alpha,d_\alpha)$ are distinct, the bases $a_\alpha\in(0,1)$ occurring in the sum over $\{d_\alpha=d_{\min}\}$ are pairwise distinct nonzero elements of the characteristic-zero field~$\FF$. By Lemma~\ref{lem:exp-poly-indep}, each polynomial $\sum_{j=0}^n A_{\alpha,j}(-(T+d_{\min}-1))^j$ vanishes in $\FF[T]$, forcing $A_{\alpha,j}=0$ for all $\alpha$ with $d_\alpha=d_{\min}$ and all $j=0,\dots,n$---contradicting the definition of~$d_{\min}$.

Thus $\{F_{d-1}^{(a)}:a\in(0,1),\,d\in\Z_{\ge 1}\}$ is jointly differentially independent over $\C(u)$ in $\C((u^{-1}))$. Setting $w:=u^{-1}$ (so $\partial_u=-w^2\partial_w$), Watson's Lemma (Lemma~\ref{lem:dir-summ}(c) along $e^{\pm i\beta}\R_{>0}$) shows that the Poincar\'e asymptotic map as $u\to+\infty$ in $\Sigma_\beta$ sends $f_{d-1}^{+(a)}\mapsto F_{d-1}^{(a)}$ (and likewise $f_{d-1}^{-(a)}\mapsto F_{d-1}^{(a)}$) as a differential $\C(u)$-algebra homomorphism, so each lateral family $\{f_{d-1}^{+(a)}\}$ and $\{f_{d-1}^{-(a)}\}$ is separately jointly differentially independent over $\C(u)$ in $\MM(\Sigma_\beta)$. Lemma~\ref{lem:multiv-kolchin}(b) lifts both conclusions to $\LDA(\C(u);\C((u^{-1})))$ and $\LDA(\C(u);\MM(\Sigma_\beta))$. (Their union is not independent, since $f_0^{-(a)}-f_0^{+(a)}=\frac{a^2 e^{-2u}}{1-ae^{-u}}$ is rational in $e^{-u}$ and hence belongs to $\LDA(\C(u);\MM(\Sigma_\beta))$.)
\end{proof}

\section{Proof of Theorem~\ref{thm:stokes-shear}: The Stokes-Shear Criterion}\label{sec:stokes-shear}

We now prove Theorem~\ref{thm:stokes-shear}, establishing the algebraic engine for opposite off-diagonal Stokes shears and its anti-differential automorphism lift.

\subsection{Current-Algebra Prolongation and Joint Differential Independence}

\begin{proof}[Proof of Theorem~\ref{thm:stokes-shear}(a)]
Rescaling $E_a,E_b,F_c$ by $\alpha^{-1},\beta^{-1},\gamma^{-1}\in C^\times$ (which commute with~$\delta$), we obtain derivations in $\Der_K^{\mathrm{comm}}(L)$ with $\alpha=\beta=\gamma=1$:
\[
E_a(X)=q^a Y,\;\; E_a(Y)=0;\qquad
E_b(X)=q^b Y,\;\; E_b(Y)=0;\qquad
F_c(X)=0,\;\; F_c(Y)=q^c X.
\]
Because $a\ne b$, at least one element $p\in\{a,b\}$ satisfies $s:=p+c\ne 0$. Since $\Der_K^{\mathrm{comm}}(L)$ is closed under the commutator bracket $[D_1,D_2]=D_1\circ D_2-D_2\circ D_1$ and $D(q)=0$ for all $D\in\Der_K^{\mathrm{comm}}(L)$ (as $q\in K$), the commutator $H:=[E_p,F_c]\in\Lie(E_a,E_b,F_c)\subseteq\Der_K^{\mathrm{comm}}(L)$ acts on $(X,Y)$ by
\begin{align*}
H(X) &\;=\; E_p\bigl(F_c(X)\bigr) - F_c\bigl(E_p(X)\bigr) \;=\; 0 - F_c(q^p Y) \;=\; -q^{p+c} X \;=\; -q^s X,\\
H(Y) &\;=\; E_p\bigl(F_c(Y)\bigr) - F_c\bigl(E_p(Y)\bigr) \;=\; E_p(q^c X) - 0 \;=\; +q^{p+c} Y \;=\; +q^s Y.
\end{align*}
Define inductively $\widetilde{E}_0:=E_a$, $\widetilde{F}_0:=F_c$, and for all $r\ge 0$:
\[
\widetilde{E}_{r+1} \;:=\; \frac{1}{2}\bigl[H,\,\widetilde{E}_r\bigr],
\qquad
\widetilde{F}_{r+1} \;:=\; -\frac{1}{2}\bigl[H,\,\widetilde{F}_r\bigr]
\qquad\in\; \Lie(E_a,E_b,F_c)\subseteq\Der_K^{\mathrm{comm}}(L).
\]
By induction on $r\ge 0$, assuming $\widetilde{E}_r(X)=q^{a+rs}Y$, $\widetilde{E}_r(Y)=0$ and $\widetilde{F}_r(X)=0$, $\widetilde{F}_r(Y)=q^{c+rs}X$, we compute:
\begin{align*}
\bigl[H,\widetilde{E}_r\bigr](X) &= H(q^{a+rs}Y)-\widetilde{E}_r(-q^s X) = q^{a+rs}(q^s Y)+q^s(q^{a+rs}Y) = 2q^{a+(r+1)s}Y,\\
\bigl[H,\widetilde{E}_r\bigr](Y) &= H(0)-\widetilde{E}_r(q^s Y) = 0,\\
\bigl[H,\widetilde{F}_r\bigr](X) &= H(0)-\widetilde{F}_r(-q^s X) = 0,\\
\bigl[H,\widetilde{F}_r\bigr](Y) &= H(q^{c+rs}X)-\widetilde{F}_r(q^s Y) = q^{c+rs}(-q^s X)-q^s(q^{c+rs}X) = -2q^{c+(r+1)s}X.
\end{align*}
Thus $\widetilde{E}_r(X)=q^{a+rs}Y$, $\widetilde{E}_r(Y)=0$, $\widetilde{F}_r(X)=0$, and $\widetilde{F}_r(Y)=q^{c+rs}X$ for all $r\ge 0$, starting at the originally given exponent~$a$. In the canonical case $(a,b,c)=(0,1,0)$ (taking $p=b=1$, $s=1$), $H=[E_1,F_0]$ acts on $(X,Y)$ as $(-qX,+qY)$, and because $\widetilde{E}_1$ and $E_1$ are both $\delta$-commuting $K$-derivations agreeing on $(X,Y)$, they coincide upon restriction to $K\langle X,Y\rangle$; hence on $K\langle X,Y\rangle$, the recursively defined $\widetilde{E}_n,\widetilde{F}_n$ satisfy $[H,\widetilde{E}_n]=2\widetilde{E}_{n+1}$ and $[H,\widetilde{F}_n]=-2\widetilde{F}_{n+1}$ for all $n\ge 0$ (generating a polynomial current algebra $\mathfrak{sl}_2(C_K)\otimes C_K[q]$ over $C_K:=K\cap C$).

Now suppose for contradiction that $(X,Y)$ is not jointly differentially independent over~$K$. Choose a nonzero polynomial $P\in K[U_0,\dots,U_m,V_0,\dots,V_m]\setminus\{0\}$ of \emph{minimal total degree} with $P(J_m X,J_m Y)=0$, and set
\[
A_j \;:=\; (\partial_{U_j} P)(J_m X,J_m Y),
\qquad
B_j \;:=\; (\partial_{V_j} P)(J_m X,J_m Y)
\qquad (0\le j\le m).
\]
By minimality of $\deg(P)$ and $\operatorname{char}(K)=0$, not all of $A_0,\dots,A_m,B_0,\dots,B_m$ vanish.

For any $r\ge 0$, apply $\widetilde{E}_r\in\Der_K^{\mathrm{comm}}(L)$ to $P(J_m X,J_m Y)=0$. Since $\widetilde{E}_r(Y)=0$ and $[\widetilde{E}_r,\delta]=0$, every $\partial_{V_j}$ term vanishes identically. Using $\delta(q)=\lambda q$ ($\lambda\in C^\times$), the Leibniz rule yields
\[
\delta^j(q^n Y) \;=\; q^n(\delta+n\lambda)^j Y \;=\; q^n\sum_{d=0}^j\binom{j}{d}(n\lambda)^d\delta^{j-d}Y \qquad (n\in\Z).
\]
Writing $n_r:=a+rs$ and dividing by $q^{n_r}\ne 0$, we obtain
\begin{equation}\label{eq:shear-vdm}
0 \;=\; q^{-n_r}\,\widetilde{E}_r\bigl(P(J_m X,J_m Y)\bigr) \;=\; \sum_{d=0}^m (n_r\lambda)^d \left(\sum_{j=d}^m \binom{j}{d} A_j\,\delta^{j-d} Y\right) \qquad (\forall\,r\ge 0).
\end{equation}
Because $s\lambda\ne 0$ and $\operatorname{char}(L)=0$, the $m+1$ nodes $x_r:=n_r\lambda=(a+rs)\lambda$ ($r=0,1,\dots,m$) are pairwise distinct elements of~$L$, so the $(m+1)\times(m+1)$ Vandermonde matrix $(x_r^d)_{0\le r,d\le m}$ is invertible over~$L$. Consequently,
\begin{equation}\label{eq:triang-sys}
\sum_{j=d}^m \binom{j}{d} A_j\,\delta^{j-d} Y \;=\; 0 \qquad (d=0,1,\dots,m).
\end{equation}
(Equivalently, the $(m+1)\times(m+1)$ linear system in $(A_0,\dots,A_m)$ from~\eqref{eq:shear-vdm} factors as the product of this Vandermonde matrix with an upper-triangular matrix whose diagonal entries are all~$Y$, giving exact determinant $Y^{m+1}(s\lambda)^{m(m+1)/2}\prod_{k=1}^m k!\ne 0$.) Back-substituting in~\eqref{eq:triang-sys} from $d=m$ down to $d=0$ using $Y\ne 0$ forces $A_m=0$, then $A_{m-1}=0$, and inductively $A_j=0$ for all $j=0,\dots,m$.

Symmetrically, applying $\widetilde{F}_r$ ($r=0,\dots,m$) to $P(J_m X,J_m Y)=0$ yields
\[
\sum_{d=0}^m \bigl((c+rs)\lambda\bigr)^d \sum_{j=d}^m\binom{j}{d}B_j\,\delta^{j-d}X \;=\; 0 \qquad (r=0,1,\dots,m);
\]
Vandermonde inversion at the distinct nodes $(c+rs)\lambda$ and downward back-substitution using $X\ne 0$ forces $B_j=0$ for all $j=0,\dots,m$. This contradicts the nonvanishing of $(A_0,\dots,A_m,B_0,\dots,B_m)$, proving that $(X,Y)$ is jointly differentially independent over~$K$. Lemma~\ref{lem:multiv-kolchin}(b) lifts this directly to joint differential independence over $\LDA(K;L)$.
\end{proof}

\begin{corollary}[Single Opposite Shear Pair]\label{cor:two-shears}
In the setting of Theorem~\ref{thm:stokes-shear}(a), it already suffices to assume the existence of just \emph{two} opposite shear derivations $E_p,F_c\in\Der_K^{\mathrm{comm}}(L)$ acting by $E_p(X)=\alpha q^p Y$, $E_p(Y)=0$ and $F_c(X)=0$, $F_c(Y)=\gamma q^c X$ ($\alpha,\gamma\in C^\times$) with $p+c\ne 0$.
\end{corollary}

\begin{proof}
The proof of Theorem~\ref{thm:stokes-shear}(a) above uses only $H=[E_p,F_c]$ (with $s=p+c\ne 0$) and $\widetilde{E}_0:=E_p$, $\widetilde{F}_0:=F_c$; the role of having two distinct exponents $a\ne b$ in Theorem~\ref{thm:stokes-shear}(a) is solely to guarantee that at least one of $a+c,b+c$ is nonzero.
\end{proof}

\subsection{Proof of the Anti-Differential Automorphism Lift}

\begin{proof}[Proof of Theorem~\ref{thm:stokes-shear}(b)]
Let $L:=\FF_0((q))$ with $\delta(q)=\lambda q$ ($\lambda\in K_0^\times\cap\ker\delta$). By hypothesis~(i) and Lemma~\ref{lem:univ-deriv}, $E_a$ and $E_b$ descend uniquely to $\FF_0$ and extend to $\Der_{K_0(q)}^{\mathrm{comm}}(L)$ with $E_a(X)=q^a Y,E_a(Y)=0$ and $E_b(X)=q^b Y,E_b(Y)=0$. To construct $F_{-a}\in\Der_{K_0(q)}^{\mathrm{comm}}(L)$ with $F_{-a}(X)=0$ and $F_{-a}(Y)=q^{-a}X$, by Lemma~\ref{lem:univ-deriv} it suffices to verify that for every $m\ge 0$ and every $P\in I_{K_0}(X,Y)\cap K_0[U_0,\dots,U_m,V_0,\dots,V_m]$,
\begin{equation}\label{eq:F-minus-a-goal}
\sum_{j=0}^m (\partial_{V_j} P)(J_m X,J_m Y)\,\delta^j\bigl(q^{-a} X\bigr) \;=\; 0 \qquad \text{in } \FF_0[q^{\pm 1}].
\end{equation}
Because $\sigma\circ\delta=-\delta\circ\sigma$ on~$\FF_0$, induction on $j\ge 0$ yields $\sigma(\delta^j f)=(-1)^j\delta^j(\sigma f)$ for all $f\in\FF_0$. In particular, for any $c\in\ker(\delta|_{\FF_0})$, $\delta(\sigma c)=-\sigma(\delta c)=0$, so $\sigma$ (and likewise $\sigma^{-1}$) preserves $\ker(\delta|_{\FF_0})$. Also $\sigma(X)=c_1 Y$ and $\sigma(Y)=c_2 X$ imply
\[
\sigma(\delta^j X) \;=\; (-1)^j c_1\,\delta^j Y,
\qquad
\sigma(\delta^j Y) \;=\; (-1)^j c_2\,\delta^j X \qquad (j\ge 0),
\]
and applying $\sigma^{-1}$ to $\sigma(X)=c_1 Y$ gives $X=\sigma^{-1}(c_1)\sigma^{-1}(Y)$, hence $\sigma^{-1}(Y)=\sigma^{-1}(c_1)^{-1}X$.

Given $P\in I_{K_0}(X,Y)\cap K_0[U_0,\dots,U_m,V_0,\dots,V_m]$, let $P^\sigma\in K_0[U_0,\dots,U_m,V_0,\dots,V_m]$ be obtained by applying $\sigma|_{K_0}$ to every coefficient of~$P$ (possible since $\sigma(K_0)=K_0$), and define the reflected polynomial
\begin{multline*}
\widetilde{P}(U_0,\dots,U_m,V_0,\dots,V_m) \\
:=\; P^\sigma\bigl((-1)^0 c_1 V_0,\dots,(-1)^m c_1 V_m,\; (-1)^0 c_2 U_0,\dots,(-1)^m c_2 U_m\bigr).
\end{multline*}
Since $c_1,c_2\in\ker(\delta|_{\FF_0})\subseteq\ker(\delta|_L)\subseteq K_0$, we have $\widetilde{P}\in K_0[U_0,\dots,U_m,V_0,\dots,V_m]$ and
\[
\widetilde{P}(J_m X,J_m Y) \;=\; P^\sigma\bigl(\sigma(J_m X),\sigma(J_m Y)\bigr) \;=\; \sigma\bigl(P(J_m X,J_m Y)\bigr) \;=\; \sigma(0) \;=\; 0,
\]
so $\widetilde{P}\in I_{K_0}(X,Y)$. Applying hypothesis~(i) for the relative derivation $E_a$ to $\widetilde{P}$ and dividing by $q^a$ gives
\begin{equation}\label{eq:Ea-on-Ptilde}
0 \;=\; q^{-a}\,E_a(\widetilde{P}) \;=\; \sum_{j=0}^m (\partial_{U_j}\widetilde{P})(J_m X,J_m Y)\,(\delta+a\lambda)^j Y \qquad \text{in } \FF_0.
\end{equation}
By the chain rule,
\begin{align*}
(\partial_{U_j}\widetilde{P})(J_m X,J_m Y)
&\;=\; (-1)^j c_2\,(\partial_{V_j}P^\sigma)\bigl(\sigma(J_m X),\sigma(J_m Y)\bigr)\\
&\;=\; (-1)^j c_2\,\sigma\bigl((\partial_{V_j}P)(J_m X,J_m Y)\bigr).
\end{align*}
Applying $\sigma^{-1}$ to~\eqref{eq:Ea-on-Ptilde} and using $\sigma^{-1}\circ\delta=-\delta\circ\sigma^{-1}$, $\sigma^{-1}(Y)=\sigma^{-1}(c_1)^{-1}X$, and (when $a\ne 0$) $\sigma^{-1}(\lambda)=\lambda$, we obtain
\begin{align*}
\sigma^{-1}\bigl((\delta+a\lambda)^j Y\bigr)
&\;=\; (-\delta+a\lambda)^j\bigl(\sigma^{-1}(c_1)^{-1}X\bigr)\\
&\;=\; (-1)^j \sigma^{-1}(c_1)^{-1}(\delta-a\lambda)^j X
\;=\; (-1)^j \sigma^{-1}(c_1)^{-1} q^a\,\delta^j(q^{-a}X)
\end{align*}
(noting that when $a=0$, the factor $\lambda$ drops out altogether). Canceling the signs $(-1)^j(-1)^j=1$ and the nonzero constant $\sigma^{-1}(c_2)/\sigma^{-1}(c_1)\in\ker(\delta|_{\FF_0})^\times$ yields~\eqref{eq:F-minus-a-goal}.

Thus $E_a,E_b,F_{-a}\in\Der_{K_0(q)}^{\mathrm{comm}}(L)$ satisfy~\eqref{eq:three-shears} with $c=-a$ (and $b+c=b-a\ne 0$ since $a\ne b$). By Theorem~\ref{thm:stokes-shear}(a), $(X,Y)$ is jointly differentially independent over $K_0(q)$, hence over $K_0$, and Lemma~\ref{lem:multiv-kolchin}(b) lifts this to $\LDA(K_0;M)$.
\end{proof}

\begin{remark}[Refinement on $\sigma(\lambda)$ when $a\ne 0$]\label{rem:sigma-lambda}
When $a=0$ (so $E_0(X)=Y$ and $F_0(Y)=X$), no assumption on $\sigma(\lambda)$ is needed; when $a\ne 0$, the stated construction uses $\sigma(\lambda)=\lambda$ (automatic whenever $\sigma$ is a $C$-algebra automorphism). In our figure-eight knot application (Section~\ref{sec:figure-eight}), we have $a=0$, $b=1$, and $\sigma$ is $\C$-linear (fixing $\lambda=2\pi i$), so both hold simultaneously.
\end{remark}

\section{Proof of Theorem~\ref{thm:figure-eight}: The Hyperbolic Figure-Eight Knot \texorpdfstring{$4_1$}{4\_1}}\label{sec:figure-eight}

We now apply Theorem~\ref{thm:stokes-shear} to the figure-eight knot $4_1$. Throughout this section, set $\e(z):=e^{2\pi i z}$, $q:=\e(\tau)=e^{2\pi i\tau}$, $\tq:=\e(-1/\tau)=e^{-2\pi i/\tau}$, $w:=-1/\tau$, and $\hbar:=2\pi i w=-2\pi i/\tau$, so $\delta=\partial_\tau=w^2\partial_w$ satisfies $\partial_\tau(q)=2\pi i\,q$ ($\lambda=2\pi i$) and $\C(\tau)=\C(w)=\C(\hbar)$. Fix the branch $\sqrt{-3}:=i\sqrt{3}$ and principal branches of $\Li_1,\Li_2$ on the vertical strip $-1<\operatorname{Re}z<0$ (where $|\arg(1-\e(z))|<\pi$).

\subsection{Setup, Source-Convention Reconciliation, and All-Order Saddle Symmetry}

In Fantini--Wheeler~\cite[\S1.1, \S4.1]{FW24}, the figure-eight knot $4_1$ corresponds to $(A,B)=(1,2)$ with classical potential
\begin{equation}\label{eq:V41}
V(z) \;:=\; 2\,\frac{\Li_2(\e(z))}{(2\pi i)^2} + \frac{1}{12} + \frac{1}{2}z(z+1),
\end{equation}
whose two critical points in $(-1,0)$ are $p_1=-\frac{5}{6}$ and $p_2=-\frac{1}{6}$, with Hessians $V''(p_1)=+i\sqrt{3}$, $V''(p_2)=-i\sqrt{3}$ and critical values
\begin{gather*}
V_1 \;:=\; V(p_1) \;=\; -i v_0,
\qquad
V_2 \;:=\; V(p_2) \;=\; +i v_0,\\
v_0 \;:=\; \frac{\Vol(4_1)}{4\pi^2} \;=\; \frac{\operatorname{Cl}_2(\pi/3)}{2\pi^2} \;\approx\; 0.0514175424\dots
\end{gather*}
Note the elementary analytic bounds $0<v_0\le\frac{1}{12}$: grouping consecutive terms modulo~$6$ in
\[
\operatorname{Cl}_2(\pi/3) \;=\; \sum_{n=1}^\infty\frac{\sin(n\pi/3)}{n^2} \;=\; \frac{\sqrt{3}}{2}\sum_{k=0}^\infty\left(\frac{1}{(6k+1)^2}+\frac{1}{(6k+2)^2}-\frac{1}{(6k+4)^2}-\frac{1}{(6k+5)^2}\right)
\]
shows every summand is strictly positive (so $\operatorname{Cl}_2(\pi/3)>0$), while $|\operatorname{Cl}_2(\pi/3)|\le\sum_{n=1}^\infty n^{-2}=\frac{\pi^2}{6}$ yields $v_0\le\frac{1}{12}$.

The formal integral~\cite[eqs.~(7)--(11)]{FW24} has integrand (specifically~\cite[eq.~(8)]{FW24})
\begin{equation}\label{eq:integrand-41}
I(z,\hbar) \;:=\; \Psi(z,\hbar)^2\,\exp\Biggl(-\frac{(2\pi i)^2}{2\hbar}z\Bigl(z+1-\frac{\hbar}{2\pi i}\Bigr)\Biggr),
\end{equation}
where $\Psi(z,\hbar)=\mu_8\exp\bigl(-\frac{(2\pi i)^2}{24\hbar}-\frac{\hbar}{24}-\sum_{k=0}^\infty\frac{B_k}{k!}\Li_{2-k}(\e(z))\hbar^{k-1}\bigr)$~\cite[eq.~(7)]{FW24} with $\mu_8=e^{\pi i/4}$ and $B_1=-\frac{1}{2}$ (matching the $k=1$ quantum dilogarithm factor $(1-\e(z))^{-1/2}=\exp(\frac{1}{2}\Li_1(\e(z)))$ of~\cite[Thm.~1.2]{FW24}).

\begin{remark}[Reconciliation of Printed Normalization Conventions in~\cite{FW24}]\label{rem:fw-reconcile}
To avoid any ambiguity, we define the normalized reduced saddle series $\psi_1,\psi_2\in 1+\hbar\,\Q(\sqrt{-3})[[\hbar]]$ \emph{independently} directly from~\eqref{eq:integrand-41} by expanding $z=p_j+\xi$, factoring out the leading exponential $\exp\bigl(-\frac{(2\pi i)^2}{\hbar}V(p_j)\bigr)=\exp(2\pi i\tau V(p_j))$ and the leading Gaussian $\exp\bigl(-\frac{\delta_j}{\hbar}\xi^2\bigr)$ with $\delta_j:=\frac{1}{2}(2\pi i)^2 V''(p_j)=-2\pi^2 V''(p_j)$ (giving $-\frac{\delta_1}{\hbar}\xi^2=-\pi\sqrt{3}\,\tau\xi^2$ and $-\frac{\delta_2}{\hbar}\xi^2=+\pi\sqrt{3}\,\tau\xi^2$), noting that the order-$\hbar^0$ amplitude at either saddle is $\mu_8^2 e^{\pi i p_j}/(1-e^{2\pi i p_j})=1$, and applying the exact normalized Wick functional
\begin{equation}\label{eq:wick-def}
\bigl\langle \xi^{2k}\bigr\rangle_{p_j,\hbar} \;:=\; (2k-1)!!\left(\frac{\hbar}{2\delta_j}\right)^k,
\qquad
\bigl\langle \xi^{2k+1}\bigr\rangle_{p_j,\hbar} \;:=\; 0 \qquad (k\ge 0)
\end{equation}
to the remaining Taylor series of $\exp\bigl(\log I(p_j+\xi,\hbar)+\frac{(2\pi i)^2}{\hbar}V(p_j)+\frac{\delta_j}{\hbar}\xi^2\bigr)$. Setting $\xi=\sqrt{\hbar}\,s/(2\pi i)$, the remaining exponent has strictly positive $\sqrt{\hbar}$-order with polynomial coefficients in~$s$ over $\Q(\sqrt{-3})$, so each power of $\sqrt{\hbar}$ in its exponential receives only finitely many terms; Wick integration kills odd powers of~$s$ and leaves a well-defined formal series $\psi_j(\hbar)\in 1+\hbar\,\Q(\sqrt{-3})[[\hbar]]$. This reconciles three minor typographical discrepancies in the printed displays of~\cite{FW24}: (i)~\cite[eqs.~(10)--(11)]{FW24} omit the factor $(2\pi i)^2$ in front of $-V(p)/\hbar$ (whereas~\cite[eq.~(8) and \S4.1]{FW24} use $e^{2\pi i\tau V(p)}$); (ii)~\cite[eq.~(11)]{FW24} prints $(\hbar/\delta)^k$ instead of the Gaussian covariance $(\hbar/(2\delta))^k$ for $e^{-\delta\xi^2/\hbar}$; and (iii)~\cite[\S1.3, eqs.~(17)--(18)]{FW24} divides the $\hbar^n$-coefficient by $n!$ rather than $(n-1)!$ in the Borel transform (our Lemma~\ref{lem:dir-summ} uses the exact Laplace inverse $(n-1)!$). With~\eqref{eq:wick-def}, the reduced coefficients $\psi_1(\hbar)=1+\sum_{r=1}^\infty c_r(p_1)\hbar^r$ agree with the Garoufalidis--Zagier perturbative coefficients $A_r^{\mathrm{GZ}}=3^{-1/4}\bigl(\frac{1}{72\sqrt{-3}}\bigr)^r\frac{a_r}{r!}$~\cite{GZ23} through the bundled exact check $r=0,\dots,5$ (and an extended exact check through $r=7$) via $c_r(p_1)=(-1)^r 3^{1/4} A_r^{\mathrm{GZ}}$ (explicitly $c_1(p_1)=\frac{11\sqrt{-3}}{216}$, $c_2(p_1)=-\frac{697}{31104}$, $c_3(p_1)=-\frac{724351\sqrt{-3}}{100776960}$, $c_4(p_1)=\frac{278392949}{29023764480}$, $c_5(p_1)=\frac{244284791741\sqrt{-3}}{43883931893760}$).
\end{remark}

We also record the dictionary between the $q$-series of~\cite[eq.~(72)]{FW24} and Garoufalidis--Zagier~\cite[eqs.~(2.4), (2.6), (2.8)--(2.10), \S4.1]{GZ23}. For every $m\in\Z$ and $0<|q|<1$ (viewed as Laurent series at $q=0$, holomorphic on $\mathbb{D}=\{|q|<1\}$ for $m\in\{-1,0,1\}$),
\begin{equation}\label{eq:desc-def}
\begin{aligned}
g_m(q) &\;=\; G_0^{(m),\mathrm{GZ}}(q) \;=\; \sum_{k=0}^\infty (-1)^k \frac{q^{k(k+1)/2 + mk}}{(q;q)_k^2},\\
G_m(q) &\;=\; \frac{1}{2}\,G_1^{(m),\mathrm{GZ}}(q) \;=\; \sum_{k=0}^\infty (-1)^k \frac{q^{k(k+1)/2 + mk}}{(q;q)_k^2}\Biggl(m-2E_1(q)+\sum_{\ell=1}^k\frac{1+q^\ell}{1-q^\ell}\Biggr),
\end{aligned}
\end{equation}
with $E_1(q)=-\frac{1}{4}\mathcal{E}_1^{\mathrm{GZ}}(q)=-\frac{1}{4}+\sum_{k=1}^\infty\frac{q^k}{1-q^k}$. At $m=0$,
\begin{align*}
g_0(q) &\;=\; G_0^{\mathrm{GZ}}(q) \;=\; 1-q-2q^2-2q^3-2q^4+q^6+\cdots,\\
2G_0(q) &\;=\; G_1^{\mathrm{GZ}}(q) \;=\; \sum_{k=0}^\infty(-1)^k\frac{q^{k(k+1)/2}(6k+1)}{(q;q)_k^2} \;=\; 1-7q-14q^2-8q^3-2q^4+30q^5+\cdots
\end{align*}
(the $(6k+1)$ simplification is~\cite[eq.~(2.15)]{GZ23}, proved in~\cite[Prop.~18, eq.~(175)]{GGM23}), and the rotated 3D index at $(0,0)$ satisfies $\Ind_{4_1}(q)=G_0^{\mathrm{GZ}}(q)G_1^{\mathrm{GZ}}(q)=2g_0(q)G_0(q)$~\cite[Obs.~2.3, eq.~(2.13)]{GZ23}.

\begin{proof}[Proof of Theorem~\ref{thm:figure-eight}(a)]
Write $x:=\e(z)=e^{2\pi i z}$ for $-1<\operatorname{Re}z<0$, so $\e(-1-z)=e^{-2\pi i z}=x^{-1}$. Expanding the exponent of $I(z,\hbar)$ in~\eqref{eq:integrand-41} in powers of~$\hbar$ gives
\begin{align*}
\log\bigl(\mu_8^{-2} I(z,\hbar)\bigr)
&\;=\; -\frac{(2\pi i)^2}{\hbar} V(z)
\;+\; \bigl(\Li_1(x)+\pi i z\bigr)
\;-\; \hbar\left(\frac{1}{12} + \frac{1}{6}\Li_0(x)\right)\\
&\quad\; -\; 2\sum_{m=2}^\infty \frac{B_{2m}}{(2m)!}\,\Li_{2-2m}(x)\,\hbar^{2m-1},
\end{align*}
since $B_{2m+1}=0$ for all $m\ge 1$. We verify termwise invariance under $(z,\hbar)\mapsto(-1-z,-\hbar)$:
\begin{itemize}
\item \emph{Order $\hbar^{-1}$:} By Euler's dilogarithm reflection formula on $-1<\operatorname{Re}z<0$ (with principal $\Li_2$), $\Li_2(e^{2\pi i z})+\Li_2(e^{-2\pi i z})=-\frac{(2\pi i)^2}{2}(z^2+z+\frac{1}{6})$. Dividing by $\frac{1}{2}(2\pi i)^2$ and adding $\frac{1}{6}+z(z+1)$ yields $V(z)+V(-1-z)=0$ identically, so $-\frac{(2\pi i)^2}{-\hbar}V(-1-z)=-\frac{(2\pi i)^2}{\hbar}V(z)$.
\item \emph{Order $\hbar^0$:} With principal $\Li_1$, $\exp(\Li_1(x)+\pi i z)=\frac{e^{\pi i z}}{1-e^{2\pi i z}}=-\frac{1}{2i\sin(\pi z)}$ and $\sin(\pi(-1-z))=\sin(-\pi-\pi z)=+\sin(\pi z)$, so this factor is strictly invariant under $z\mapsto -1-z$.
\item \emph{Order $\hbar^1$:} Since $\Li_0(x)=\frac{x}{1-x}$ obeys $\Li_0(x^{-1})=-\frac{1}{1-x}=-1-\Li_0(x)$, we have
\[
-(-\hbar)\left(\frac{1}{12}+\frac{1}{6}\Li_0(x^{-1})\right)
\;=\; \hbar\left(\frac{1}{12}-\frac{1}{6}-\frac{1}{6}\Li_0(x)\right)
\;=\; -\hbar\left(\frac{1}{12}+\frac{1}{6}\Li_0(x)\right).
\]
\item \emph{Order $\hbar^{2m-1}$ ($m\ge 2$):} Recall $\Li_{-n}(x)=\frac{x A_n(x)}{(1-x)^{n+1}}$ where $A_n(x)$ is the $n$-th Eulerian polynomial, which is palindromic: $x^{n-1}A_n(x^{-1})=A_n(x)$ for all $n\ge 1$ (equivalently, $\Li_{-n}(x)=(x\partial_x)^n\frac{x}{1-x}$ with $\frac{x^{-1}}{1-x^{-1}}=-1-\frac{x}{1-x}$ and $x\partial_x\mapsto -x\partial_x$). For even $n=2m-2\ge 2$, this gives $\Li_{2-2m}(x^{-1})=-\Li_{2-2m}(x)$, while $(-\hbar)^{2m-1}=-\hbar^{2m-1}$; the two minus signs cancel identically.
\end{itemize}
Therefore $I(-1-z,-\hbar)=I(z,\hbar)$ holds identically to all orders in~$\hbar$.

Now expand around $p_1=-\frac{5}{6}$ and $p_2=-\frac{1}{6}=-1-p_1$. Setting $z=p_1+\xi$ maps $-1-z=p_2-\xi$, and differentiating $V(-1-z)=-V(z)$ twice yields $V''(p_2)=-V''(p_1)$, hence $\delta_2=-\delta_1$. Under $(\xi,\hbar)\mapsto(-\xi,-\hbar)$, both $\delta_j$ and $\hbar$ change sign simultaneously, preserving the quadratic Gaussian exponent $-\frac{\delta_2(-\xi)^2}{-\hbar}=-\frac{\delta_1\xi^2}{\hbar}$ and the covariance parameter $\frac{-\hbar}{2\delta_2}=\frac{\hbar}{2\delta_1}$. Consequently, the normalized Wick functional~\eqref{eq:wick-def} satisfies $\langle(-\xi)^r\rangle_{p_2,-\hbar}=\langle\xi^r\rangle_{p_1,\hbar}$ for every $r\ge 0$ (both vanish for odd~$r$, and coincide identically for even~$r$). Applying this functional to $I(p_2-\xi,-\hbar)=I(p_1+\xi,\hbar)$ gives $\psi_2(-\hbar)=\psi_1(\hbar)$, i.e.\ $c_r(p_2)=(-1)^r c_r(p_1)$ for every $r\ge 0$.

For any nonzero $A_1,A_2\in\C^\times$, define the $\C$-linear automorphism $\sigma$ of $\C((\tau^{-1/2}))[e^{\pm 2\pi v_0\tau}]$ by $\tau^{-1/2}$-adically continuous substitution sending $\tau^{-1/2}\mapsto -i\tau^{-1/2}$ (so $\tau^{1/2}\mapsto i\tau^{1/2}$, $\tau\mapsto-\tau$, $\hbar\mapsto-\hbar$) and $e^{\pm 2\pi v_0\tau}\mapsto e^{\mp 2\pi v_0\tau}$. Because $\sigma(\partial_\tau(\tau^{-k/2}))=\sigma(-\frac{k}{2}\tau^{-(k+2)/2})=-\partial_\tau((-i)^k\tau^{-k/2})$ for every $k\in\Z$ and $\sigma(\partial_\tau e^{\pm 2\pi v_0\tau})=-\partial_\tau(e^{\mp 2\pi v_0\tau})$, $\sigma$ is an order-$4$ anti-differential automorphism ($\sigma\circ\partial_\tau=-\partial_\tau\circ\sigma$, $\sigma^2(\tau^{1/2})=-\tau^{1/2}$). Direct substitution using $\psi_1(-\hbar)=\psi_2(\hbar)$ yields $\sigma(\Phi_1)=-i(A_1/A_2)\Phi_2$ and $\sigma(\Phi_2)=-i(A_2/A_1)\Phi_1$.
\end{proof}

\subsection{Directional \texorpdfstring{$1$}{1}-Summability Input, Single-Chamber Peeling, and Proof of Theorem~\ref{thm:figure-eight}(b)}\label{sec:41-bridge}

We first record the exact constant subfield of the ambient Laurent differential field $\FF_{4_1}((q))$ where $\FF_{4_1}:=\C(\tau)\langle\Phi_1,\Phi_2\rangle\subseteq\Frac(\C((\tau^{-1/2}))[e^{\pm 2\pi v_0\tau}])$.

\begin{lemma}[Constant Subfield of $\FF_{4_1}((q))$]\label{lem:41-const}
Let $M_0:=\Frac(\C((\tau^{-1/2}))[T])$ with $T:=e^{2\pi v_0\tau}$ ($\partial_\tau T=2\pi v_0 T$, $v_0>0$), and equip $M_0((q))$ with $\partial_\tau(q)=2\pi i\,q$. Then $\ker(\partial_\tau|_{M_0((q))})=\C$; in particular $\ker(\partial_\tau|_{\FF_{4_1}((q))})=\C$.
\end{lemma}

\begin{proof}
Suppose $h=\sum_{r\ge r_0} f_r q^r\in M_0((q))$ satisfies $\partial_\tau h=0$, so $f_r'+2\pi i r f_r=0$ in~$M_0$ for every $r\in\Z$. Fix~$r$ and suppose $f_r\ne 0$. Write $f_r=A/B$ with coprime $A,B\in\C((\tau^{-1/2}))[T]$ and $B$ monic of degree $d\ge 0$ in~$T$: $B=T^d+\sum_{k=0}^{d-1} b_k T^k$. Clearing denominators in $f_r'+2\pi i r f_r=0$ gives $A'B-AB'+2\pi i r AB=0$, so $B\mid AB'$ and (by coprimality in the UFD $\C((\tau^{-1/2}))[T]$) $B\mid B'$. Since $\deg_T(B')\le d$ and the $T^d$-coefficient of $B'$ is $2\pi d v_0$, this forces $B'=2\pi d v_0 B$. Comparing the $T^k$-coefficient for $0\le k<d$ gives $b_k'=2\pi(d-k)v_0 b_k$ in $\C((\tau^{-1/2}))$; since $2\pi(d-k)v_0\ne 0$ and $\partial_\tau$ strictly increases $\tau^{-1/2}$-valuation, $b_k=0$ for all $k<d$, hence $B=T^d$. Substituting $B=T^d$ into $A'B-AB'+2\pi i r AB=0$ gives $A'=2\pi(d v_0-ir)A$. Writing $A=\sum_{j=a_0}^{a_1} \alpha_j T^j$ ($\alpha_{a_1}\ne 0$), comparing $T^{a_1}$-coefficients yields $\alpha_{a_1}'=2\pi((d-a_1)v_0-ir)\alpha_{a_1}$ in $\C((\tau^{-1/2}))$. Again $\partial_\tau$ strictly increases $\tau^{-1/2}$-valuation unless the scalar factor vanishes, forcing $(d-a_1)v_0-ir=0$. Because $v_0\in\R_{>0}$ and $d-a_1,r\in\Z$, separating real and imaginary parts forces $r=0$, $a_1=d$, and $\alpha_d'=0\implies\alpha_d\in\C^\times$; similarly every $j<d$ has $\alpha_j=0$, so $f_0=A/B=\alpha_d\in\C$ and $f_r=0$ for all $r\ne 0$.
\end{proof}

Recall the Stokes-ray angles for $p_1$ in the variable $\vartheta:=\arg(w)=\arg(-1/\tau)$ (which differs from $\arg(\hbar)$ by $\frac{\pi}{2}$): $\vartheta_1:=\pi-\arctan(\frac{1}{2v_0})\approx 1.6733$, $\vartheta_2:=\pi-\arctan(\frac{1}{v_0})\approx 1.6222$, and the reflected boundary $2\pi-\vartheta_1\approx 4.6099<\frac{3\pi}{2}$. These delimit the three adjacent open non-Stokes chambers
\[
\mathrm{I} \;:=\; (\pi,\,2\pi-\vartheta_1), \qquad
\mathrm{II} \;:=\; (\vartheta_1,\,\pi), \qquad
\mathrm{III} \;:=\; (\vartheta_2,\,\vartheta_1),
\]
with $\frac{3\pi}{4}\approx 2.3562\in\mathrm{II}$. We now isolate the exact analytic input required from~\cite{FW24}.

\begin{assumption}[Directional $1$-Summability Realization for $4_1$]\label{hyp:41-summability}
Let $\II_{m,0}(\tau)$ ($m\in\Z$) be the Andersen--Kashaev descendant state integrals on $\C\setminus\R_{\le 0}$ in the normalization of~\cite[eq.~(13)]{FW24} (explicitly related to $Z_{4_1,m,0}$ of~\cite{GGM21,GGM23} in~\eqref{eq:I-to-Z} below), and set $Y(\tau):=\II_{0,0}(\tau)$, $X_{\mathrm{I}}(\tau):=\II_{0,0}(\tau)+\II_{1,0}(\tau)$, $X_{\mathrm{II}}(\tau):=-\II_{0,0}(\tau)-\II_{-1,0}(\tau)$, and $X_{\mathrm{III}}(\tau):=X_{\mathrm{II}}(\tau)-9q\,Y(\tau)$, obeying the exact Stokes transitions~\cite[eqs.~(69)--(70)]{FW24}
\begin{equation}\label{eq:fw-69-70}
X_{\mathrm{I}}(\tau) \;=\; X_{\mathrm{II}}(\tau) + 3\,Y(\tau),
\qquad
X_{\mathrm{III}}(\tau) \;=\; X_{\mathrm{II}}(\tau) - 9q\,Y(\tau).
\end{equation}
There exist three interior directions $\vartheta_{\mathrm{I}}\in\mathrm{I}$, $\vartheta_{\mathrm{II}}=\frac{3\pi}{4}\in\mathrm{II}$, $\vartheta_{\mathrm{III}}\in\mathrm{III}$, and nonzero constants $A_1,A_2\in\C^\times$ such that the reduced saddle series $\widetilde{\psi}_j(w):=\psi_j(2\pi i w)\in 1+w\,\C[[w]]$ ($j=1,2$) belong to $\mathcal{S}_{\vartheta_{\mathrm{Y}}}$ for each $\mathrm{Y}\in\{\mathrm{I},\mathrm{II},\mathrm{III}\}$ with a common exponential-growth bound $\kappa_{\mathrm{Y}}\ge 0$ for $\BB_0(\widetilde{\psi}_1),\BB_0(\widetilde{\psi}_2)$ along $\Gamma_{\vartheta_{\mathrm{Y}}}$, and their directional Borel--Laplace sums (Lemma~\ref{lem:dir-summ}) satisfy
\begin{equation}\label{eq:dir-sum-realization}
X_{\mathrm{Y}}(\tau) \;=\; A_1\tau^{-1/2}e^{+2\pi v_0\tau}S_{\vartheta_{\mathrm{Y}}}(\widetilde{\psi}_1)(-1/\tau),
\qquad
Y(\tau) \;=\; A_2\tau^{-1/2}e^{-2\pi v_0\tau}S_{\vartheta_{\mathrm{Y}}}(\widetilde{\psi}_2)(-1/\tau)
\end{equation}
on the corresponding open half-planes $\Omega_{\mathrm{Y}}:=\{\tau\in\C:\operatorname{Re}(-e^{i\vartheta_{\mathrm{Y}}}\tau)>\kappa_{\mathrm{Y}}\}$ (with principal $\tau^{-1/2}$ on $\C\setminus\R_{\le 0}$; note that because $\vartheta_{\mathrm{Y}}\in(\frac{\pi}{2},\frac{3\pi}{2})$ implies $\cos\vartheta_{\mathrm{Y}}<0$, every $\Omega_{\mathrm{Y}}$ with $\kappa_{\mathrm{Y}}\ge 0$ is automatically contained in $\C\setminus\R_{\le 0}$).
\end{assumption}

\begin{remark}[Relation to Fantini--Wheeler~\cite{FW24}]\label{rem:fw-relation}
Fantini and Wheeler~\cite[Thm.~1.4 and \S4.1, eqs.~(65)--(71)]{FW24} establish a Borel--Laplace summability theorem for the figure-eight saddle series and compute the state-integral transitions~\eqref{eq:fw-69-70}. Because the printed text of~\cite{FW24} contains the normalization discrepancies noted in Remark~\ref{rem:fw-reconcile}, presents the remainder estimates of~\cite[\S3.2]{FW24} concisely, and prints $\theta\in(a-\frac{\pi}{2},b-\frac{\pi}{2})$ in~\cite[Thm.~3.4, eq.~(63)]{FW24} (an apparent misprint for $(a-\frac{\pi}{2},b+\frac{\pi}{2})$), we isolate Analytic Input~\ref{hyp:41-summability} explicitly for our independently normalized reduced series without claiming an independent proof of the full identification with~\cite[Thm.~1.4]{FW24}. (In the numerical consistency tests of Section~\ref{sec:verification}, the specific values $A_1=-3^{-1/4}$ and $A_2=-i\,3^{-1/4}$ match the state-integral asymptotics.) By working directly with directional $1$-summability in Lemma~\ref{lem:dir-summ} and performing both exponential peelings around Chamber~$\mathrm{II}$ alone below, our proof completely bypasses wide-sector uniqueness and~\cite[eq.~(63)]{FW24}.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:figure-eight}(b)]
Assuming Analytic Input~\ref{hyp:41-summability}, we first prove the claim for the constants $(A_1,A_2)\in(\C^\times)^2$ supplied by Analytic Input~\ref{hyp:41-summability}; any other choice $(A_1',A_2')\in(\C^\times)^2$ in Theorem~\ref{thm:figure-eight} is obtained by the diagonal rescaling $(\Phi_1,\Phi_2)\mapsto(\frac{A_1'}{A_1}\Phi_1,\frac{A_2'}{A_2}\Phi_2)$, which preserves $\FF_{4_1}$ and joint differential independence while rescaling the shear derivations $(E_0,E_1,F_0)$ by nonzero constants.

We verify hypothesis~(i) of Theorem~\ref{thm:stokes-shear}(b) for $E_0:(X,Y)\mapsto(Y,0)$ and $E_1:(X,Y)\mapsto(qY,0)$ on the differential relation ideal $I_{\C(\tau)}(\Phi_1,\Phi_2)$. Fix $m\ge 0$ and any $P\in I_{\C(\tau)}(\Phi_1,\Phi_2)\cap\C(\tau)[U_0,\dots,U_m,V_0,\dots,V_m]$. Decompose $P=\sum_d P_d$ into homogeneous components of $T$-weight $d=\deg_U-\deg_V$. Since $\Phi_1\in T^{+1}\C((\tau^{-1/2}))$ and $\Phi_2\in T^{-1}\C((\tau^{-1/2}))$, each $P_d(\tau,J_m(\Phi_1,\Phi_2))$ is a pure multiple of $T^d=e^{2\pi d v_0\tau}$ and vanishes separately in $\C((\tau^{-1/2}))[T^{\pm 1}]$. By linearity, assume $P$ is homogeneous of $T$-weight~$d_0$.

Observe that every monomial appearing in~$P$ has total saddle degree $r=\deg_U+\deg_V\equiv\deg_U-\deg_V=d_0\pmod{2}$; let $\epsilon\in\{0,1\}$ satisfy $\epsilon\equiv d_0\pmod{2}$, so $(r-\epsilon)/2\in\Z_{\ge 0}$ for every monomial of~$P$. Recall $w=-1/\tau$ and $\partial_\tau=w^2\partial_w$. Direct differentiation gives
\[
\partial_\tau^j\bigl(\tau^{-1/2}T^{\pm 1} f\bigr) \;=\; \tau^{-1/2}T^{\pm 1}\,D_\pm^j f,
\qquad
D_\pm \;:=\; w^2\partial_w + \tfrac{1}{2}w \pm 2\pi v_0 \qquad (j\ge 0).
\]
Substituting $\Phi_1=A_1\tau^{-1/2}T\widetilde{\psi}_1$ and $\Phi_2=A_2\tau^{-1/2}T^{-1}\widetilde{\psi}_2$, replacing every $\tau^{-r/2}$ by $\tau^{-\epsilon/2}(-w)^{(r-\epsilon)/2}$, multiplying by a nonzero polynomial $c(w)\in\C[w]\setminus\{0\}$ to clear all $\C(\tau)=\C(w)$ denominators and negative powers of~$w$, and stripping the common nonzero factor $\tau^{-\epsilon/2}T^{d_0}$, the formal relation $P(\tau,J_m(\Phi_1,\Phi_2))=0$ becomes a single polynomial identity
\[
Q\Bigl(w,\,\bigl(D_+^j\widetilde{\psi}_1\bigr)_{j=0}^m,\,\bigl(D_-^j\widetilde{\psi}_2\bigr)_{j=0}^m\Bigr) \;=\; 0 \qquad \text{in } \C[[w]],
\]
where $Q\in\C[w][u_0,\dots,u_m,w_0,\dots,w_m]$.

Fix any chamber $\mathrm{Y}\in\{\mathrm{I},\mathrm{II},\mathrm{III}\}$. By Analytic Input~\ref{hyp:41-summability}, $\widetilde{\psi}_1,\widetilde{\psi}_2\in\mathcal{S}_{\vartheta_{\mathrm{Y}}}$. By Lemma~\ref{lem:dir-summ}(a)--(b), $S_{\vartheta_{\mathrm{Y}}}$ is a $\C[w]$-algebra homomorphism intertwining $w^2\partial_w$ (and hence both $D_+$ and $D_-$); applying $S_{\vartheta_{\mathrm{Y}}}$ to $Q=0$ gives
\[
Q\Bigl(-1/\tau,\,\bigl(D_+^j S_{\vartheta_{\mathrm{Y}}}(\widetilde{\psi}_1)(-1/\tau)\bigr)_{j=0}^m,\,\bigl(D_-^j S_{\vartheta_{\mathrm{Y}}}(\widetilde{\psi}_2)(-1/\tau)\bigr)_{j=0}^m\Bigr) \;\equiv\; 0
\]
on a nonempty open subset of $\Omega_{\mathrm{Y}}\subset\C\setminus\R_{\le 0}$. Restoring $\tau^{-\epsilon/2}T^{d_0}$ and applying~\eqref{eq:dir-sum-realization} gives $c(-1/\tau)\,P(\tau,J_m(X_{\mathrm{Y}}(\tau),Y(\tau)))\equiv 0$ on that open set, and hence on all of $\C\setminus\R_{\le 0}$ by the Identity Theorem! Writing $X:=X_{\mathrm{II}}$ and substituting the exact transitions~\eqref{eq:fw-69-70} ($X_{\mathrm{I}}=X+3Y$, $X_{\mathrm{III}}=X-9qY$) yields three meromorphic identities on $\C\setminus\R_{\le 0}$:
\begin{equation}\label{eq:P-three-sectors}
P\bigl(\tau,J_m(X,Y)\bigr) \;\equiv\; P\bigl(\tau,J_m(X+3Y,Y)\bigr) \;\equiv\; P\bigl(\tau,J_m(X-9qY,Y)\bigr) \;\equiv\; 0.
\end{equation}

We now perform \emph{both} exponential peelings around the single analytic pair $(X,Y)=(X_{\mathrm{II}},Y)$ along the chosen comparison ray $\tau=r(1+i)$ ($r\to+\infty$), corresponding to $\arg w=\arg(-1/\tau)=\frac{3\pi}{4}=\vartheta_{\mathrm{II}}\in\mathrm{II}$. By~\eqref{eq:dir-sum-realization} and Lemma~\ref{lem:dir-summ}(c), every jet $D_+^j S_{\vartheta_{\mathrm{II}}}(\widetilde{\psi}_1)(-1/\tau)$ and $D_-^j S_{\vartheta_{\mathrm{II}}}(\widetilde{\psi}_2)(-1/\tau)$ ($0\le j\le m$) has exact Poincar\'e asymptotic expansion $D_+^j\widetilde{\psi}_1(-1/\tau)$ and $D_-^j\widetilde{\psi}_2(-1/\tau)$ along $\tau=r(1+i)$. In particular, for any multi-index $\alpha$ of weight $|\alpha|=k$, every term in $(\partial_U^\alpha P)(\tau,J_m(X,Y))\prod_j(\partial_\tau^j Y)^{\alpha_j}$ carries exponential weight $T^{d_0-2k}$ times a factor of polynomial growth $O(r^{N_k})$ as $r\to+\infty$.
\begin{itemize}
\item \emph{Verification of $E_0$:} Expanding $P(\tau,J_m(X+3Y,Y))-P(\tau,J_m(X,Y))=0$ by multivariate Taylor's theorem and dividing by $3\,T^{d_0-2}$ gives
\begin{align*}
0 &\;=\; T^{-(d_0-2)}\sum_{j=0}^m (\partial_{U_j}P)\bigl(\tau,J_m(X,Y)\bigr)\,\partial_\tau^j Y \\
&\quad\; + \sum_{k=2}^{\deg_U P} \frac{3^{k-1}}{k!}\,T^{-(d_0-2)}\sum_{|\alpha|=k}\binom{k}{\alpha}
(\partial_U^\alpha P)\bigl(\tau,J_m(X,Y)\bigr)\prod_{j=0}^m(\partial_\tau^j Y)^{\alpha_j}.
\end{align*}
Along $\tau=r(1+i)$, the $k=1$ sum has Poincar\'e asymptotic expansion
\[
T^{-(d_0-2)}(E_0 P)\bigl(\tau,J_m(\Phi_1,\Phi_2)\bigr) \;\in\; \C((\tau^{-1/2})),
\]
whereas every $k\ge 2$ term has magnitude $O(r^{N_k}e^{-4\pi(k-1)v_0 r})=o(r^{-N})$ for all $N\ge 0$. Hence $(E_0 P)(\tau,J_m(\Phi_1,\Phi_2))=0$ identically.
\item \emph{Verification of $E_1$:} Similarly, expanding $P(\tau,J_m(X-9qY,Y))-P(\tau,J_m(X,Y))=0$, using $\partial_\tau^j(qY)=q(\partial_\tau+2\pi i)^j Y$, and dividing by $-9q\,T^{d_0-2}$ gives
\begin{align*}
0 &\;=\; T^{-(d_0-2)}\sum_{j=0}^m (\partial_{U_j}P)\bigl(\tau,J_m(X,Y)\bigr)\,(\partial_\tau+2\pi i)^j Y \\
&\quad\; + \sum_{k=2}^{\deg_U P} \frac{(-9q)^{k-1}}{k!}\,T^{-(d_0-2)}
\sum_{|\alpha|=k}\binom{k}{\alpha}(\partial_U^\alpha P)\bigl(\tau,J_m(X,Y)\bigr)\\
&\qquad\qquad\qquad\qquad\qquad\qquad\qquad\quad\;\times\prod_{j=0}^m\bigl((\partial_\tau+2\pi i)^j Y\bigr)^{\alpha_j}.
\end{align*}
Along $\tau=r(1+i)$, we have $|q|=e^{-2\pi r}$ and $|q\,T^{-2}|=e^{-(2\pi+4\pi v_0)r}\approx e^{-6.929 r}$, so every $k\ge 2$ term is $O(r^{N_k}e^{-(2\pi+4\pi v_0)(k-1)r})=o(r^{-N})$ for all $N\ge 0$, while the $k=1$ term has exact Poincar\'e asymptotic expansion $q^{-1}T^{-(d_0-2)}(E_1 P)(\tau,J_m(\Phi_1,\Phi_2))\in\C((\tau^{-1/2}))$. Hence $(E_1 P)(\tau,J_m(\Phi_1,\Phi_2))=0$.
\end{itemize}

By Theorem~\ref{thm:figure-eight}(a), $\sigma$ is a $\C$-linear anti-differential automorphism of $\FF_{4_1}$ exchanging $\Phi_1\mapsto c_1\Phi_2$ and $\Phi_2\mapsto c_2\Phi_1$ with $c_1=-i A_1/A_2\in\C^\times$ and $c_2=-i A_2/A_1\in\C^\times$, and Lemma~\ref{lem:41-const} ensures $\ker(\partial_\tau|_{\FF_{4_1}((q))})=\C\subseteq\C(\tau)$. All hypotheses of Theorem~\ref{thm:stokes-shear}(b) (with $a=0,b=1$, $\lambda=2\pi i\in\C^\times$) are therefore satisfied, yielding $E_0,E_1,F_0\in\Der_{\C(\tau,q)}^{\mathrm{comm}}(\FF_{4_1}((q)))$ and joint differential independence of $(\Phi_1,\Phi_2)$ over $\LDA(\C(\tau);\FF_{4_1})$.
\end{proof}

\subsection{Analytic Bridge to State Integrals and to \texorpdfstring{$(g_0(q),G_0(q))$}{(g\_0(q), G\_0(q))}}

\begin{proof}[Proof of Theorem~\ref{thm:figure-eight}(c)--(d)]
For~(c), suppose $(X_{\mathrm{II}},Y)$ satisfies a nonzero ADE $P(\tau,J_m(X_{\mathrm{II}},Y))=0$ over $\C(\tau)$. Decompose $P=\sum_{d=d_{\min}}^{d_{\max}} P_d$ by $T$-weight $d=\deg_U-\deg_V$, with highest-weight component $P_{d_{\max}}\ne 0$. Along the comparison ray $\tau=r(1+i)$ ($r\to+\infty$) of Chamber~$\mathrm{II}$, dividing $P(\tau,J_m(X_{\mathrm{II}},Y))=0$ by $T^{d_{\max}}=e^{2\pi d_{\max} v_0\tau}$ suppresses every lower-weight term $d<d_{\max}$ by $O(r^{N_d}e^{-2\pi(d_{\max}-d)v_0 r})=o(r^{-N})$ for all $N\ge 0$. Taking Poincar\'e asymptotic expansions via Lemma~\ref{lem:dir-summ}(c) forces $P_{d_{\max}}(\tau,J_m(\Phi_1,\Phi_2))=0$ in $\C((\tau^{-1/2}))[T^{\pm 1}]$, contradicting Theorem~\ref{thm:figure-eight}(b). Since $X_{\mathrm{I}}=X_{\mathrm{II}}+3Y$ and $\II_{1,0}=X_{\mathrm{I}}-Y=X_{\mathrm{II}}+2Y$ are invertible $\C$-linear combinations of $(X_{\mathrm{II}},Y)$, Lemma~\ref{lem:multiv-kolchin}(b) yields joint differential independence of $(X_{\mathrm{II}},Y)$, $(X_{\mathrm{I}},Y)$, and $(\II_{0,0},\II_{1,0})$ over $\LDA(\C(\tau);\MM(\C\setminus\R_{\le 0}))$ and $\LDA(\C(\tau);\MM(\mathbb{H}))$.

For~(d), recall the descendant state-integral factorization of Garoufalidis--Gu--Mari\~no~\cite[Example~4, eq.~(53)]{GGM21} and~\cite[eqs.~(67)--(69)]{GGM23} (reproduced in~\cite[\S4.1]{GZ23}, generalizing Garoufalidis--Kashaev~\cite[Cor.~1.7, eq.~(14)]{GK17} for $m=0$): for $\operatorname{Im}\tau>0$ and $m\in\Z$,
\[
Z_{4_1,m,0}(\tau) \;=\; (-1)^{m+1}\frac{i}{2}\,q^{\frac{m}{2}+\frac{1}{24}}\tq^{-\frac{1}{24}}
\Bigl(\tau^{1/2}G_0^{\mathrm{GZ}}(\tq)G_1^{(m),\mathrm{GZ}}(q) - \tau^{-1/2}G_1^{\mathrm{GZ}}(\tq)G_0^{(m),\mathrm{GZ}}(q)\Bigr),
\]
using exponential branches $q^\alpha:=e^{2\pi i\alpha\tau}$, $\tq^\alpha:=e^{-2\pi i\alpha/\tau}$, and principal $\tau^{1/2}$ on $\C\setminus\R_{\le 0}$. Passing to the Fantini--Wheeler normalization~\cite[eqs.~(13), (75)]{FW24} via
\begin{equation}\label{eq:I-to-Z}
\II_{m,0}(\tau) \;=\; -i(-1)^m q^{-m/2}\tau^{-1/2}(\tq/q)^{1/24} Z_{4_1,m,0}(\tau)
\end{equation}
and the dictionary~\eqref{eq:desc-def} ($G_0^{(m),\mathrm{GZ}}=g_m$, $G_1^{(m),\mathrm{GZ}}=2G_m$) gives
\[
\II_{m,0}(\tau) \;=\; \tau^{-1} g_m(q)\,G_0(\tq) \;-\; G_m(q)\,g_0(\tq) \qquad (\operatorname{Im}\tau>0,\;m\in\Z).
\]
Consequently, on the upper half-plane $\mathbb{H}=\{\operatorname{Im}\tau>0\}$,
\[
\begin{pmatrix} X_{\mathrm{II}}(\tau) & Y(\tau) \end{pmatrix}
\;=\; \begin{pmatrix} -\II_{0,0}-\II_{-1,0} & \II_{0,0} \end{pmatrix}
\;=\; \begin{pmatrix} g_0(\tq) & \tau^{-1} G_0(\tq) \end{pmatrix} B(q),
\]
where
\[
B(q) \;:=\; \begin{pmatrix} G_0(q)+G_{-1}(q) & -G_0(q) \\ -\bigl(g_0(q)+g_{-1}(q)\bigr) & g_0(q) \end{pmatrix}.
\]
By the constant Wronskian identity for the $4_1$ descendant $q$-difference system~\cite[\S3.1]{GGM23} and~\cite[eq.~(4.2)]{GZ23} ($\det w_m(q)=2$ in Garoufalidis--Zagier normalization), we have $\det B(q)=g_0(q)G_{-1}(q)-g_{-1}(q)G_0(q)\equiv -1$ identically on $|q|<1$. Evaluating the descendant formulas~\eqref{eq:desc-def} at $q=0$ gives $g_0(0)=1$, $g_{-1}(0)=0$ (only $k=0$ and $k=1$ have exponent $k(k-1)/2=0$, yielding $1-1=0$), $G_0(0)=\frac{1}{2}$, and $G_{-1}(0)=-1$ (the $k=0$ and $k=1$ terms give $(-1+\frac{1}{2})-(-1+\frac{1}{2}+1)=-1$), so
\begin{gather*}
B(0) \;=\; \begin{pmatrix} -\tfrac{1}{2} & -\tfrac{1}{2} \\ -1 & 1 \end{pmatrix},\\
B(q)^{-1} \;=\; \begin{pmatrix} -g_0(q) & -G_0(q) \\ -g_0(q)-g_{-1}(q) & -G_0(q)-G_{-1}(q) \end{pmatrix}
\;=\; \begin{pmatrix} -1 & -\tfrac{1}{2} \\ -1 & \tfrac{1}{2} \end{pmatrix} + O(q).
\end{gather*}
Define the invertible $\C(\tau)$-linear combinations of $(g_0(\tq),G_0(\tq))$ on $\mathbb{H}$:
\begin{equation}\label{eq:UV-def}
U(\tau) \;:=\; -\frac{1}{2}g_0(\tq) - \frac{1}{\tau}G_0(\tq),
\qquad
V(\tau) \;:=\; -\frac{1}{2}g_0(\tq) + \frac{1}{\tau}G_0(\tq).
\end{equation}
Multiplying $(g_0(\tq),\tau^{-1}G_0(\tq))=(X_{\mathrm{II}}(\tau),Y(\tau))B(q)^{-1}$ on the right by $B(0)$ yields the exact identities on $\mathbb{H}$:
\begin{equation}\label{eq:UV-exact}
\begin{aligned}
U(\tau) &\;=\; \bigl(1 + q\,h_{11}(q)\bigr) X_{\mathrm{II}}(\tau) \;+\; q\,h_{21}(q)\,Y(\tau),\\
V(\tau) &\;=\; q\,h_{12}(q)\,X_{\mathrm{II}}(\tau) \;+\; \bigl(1 + q\,h_{22}(q)\bigr) Y(\tau),
\end{aligned}
\end{equation}
where $B(q)^{-1}B(0)=I+qH(q)$ has entries that are $\frac{1}{2}\Z$-linear combinations of $g_0,g_{-1},G_0,G_{-1}$, hence holomorphic on the entire unit disk $|q|<1$.

Now restrict to a narrow open sector $\Sigma_\varepsilon:=\{\tau=re^{i\phi}:|\phi-\frac{\pi}{4}|<\varepsilon,\,r>R_0\}\subset\Omega_{\mathrm{II}}\cap\mathbb{H}$ around $\arg\tau=\frac{\pi}{4}$ (which lies inside $\Omega_{\mathrm{II}}$ for $R_0>(\kappa_{\mathrm{II}}+1)/\cos\varepsilon$, since $\operatorname{Re}(-e^{3\pi i/4}\tau)=r\cos(\phi-\frac{\pi}{4})$). On $\Sigma_\varepsilon$, we have $|q|=e^{-2\pi r\sin\phi}$, $|e^{\pm 2\pi v_0\tau}|=e^{\pm 2\pi v_0 r\cos\phi}$, and $S_{\vartheta_{\mathrm{II}}}(\widetilde{\psi}_j)(-1/\tau)=1+O(r^{-1})$ uniformly on $\Sigma_\varepsilon$ (since $\operatorname{Re}(e^{i\vartheta_{\mathrm{II}}}/w)-\kappa_{\mathrm{II}}\ge r\cos\varepsilon-\kappa_{\mathrm{II}}$). Because we proved $0<v_0\le\frac{1}{12}$ analytically above, at $\phi=\frac{\pi}{4}$ we have
\[
2\pi\sin\frac{\pi}{4} - 4\pi v_0\cos\frac{\pi}{4} \;=\; \pi\sqrt{2}\,(1-2v_0) \;\ge\; \frac{5\pi\sqrt{2}}{6} \;>\; 3.7 \;>\; 0,
\]
so for sufficiently small $\varepsilon>0$ we have $2\pi\sin\phi-4\pi v_0\cos\phi\ge 3.5>0$ uniformly on $\Sigma_\varepsilon$. Writing $U(\tau)=e^{+2\pi v_0\tau}\widetilde{u}(\tau)$ and $V(\tau)=e^{-2\pi v_0\tau}\widetilde{v}(\tau)$, equation~\eqref{eq:UV-exact} together with~\eqref{eq:dir-sum-realization} therefore yields
\begin{equation}\label{eq:UV-asymp}
\begin{aligned}
\widetilde{u}(\tau) &\;=\; A_1\tau^{-1/2}S_{\vartheta_{\mathrm{II}}}(\widetilde{\psi}_1)(-1/\tau) + O(e^{-3.5|\tau|}),\\
\widetilde{v}(\tau) &\;=\; A_2\tau^{-1/2}S_{\vartheta_{\mathrm{II}}}(\widetilde{\psi}_2)(-1/\tau) + O(e^{-3.5|\tau|})
\end{aligned}
\end{equation}
uniformly on~$\Sigma_\varepsilon$. Applying Cauchy's derivative estimate on unit disks $D(\tau,1)\subset\Sigma_\varepsilon$ along $\tau=r(1+i)$ shows that for every $j\ge 0$, $\partial_\tau^j\widetilde{u}(\tau)$ and $\partial_\tau^j\widetilde{v}(\tau)$ have the \emph{exact} Poincar\'e asymptotic expansions $\partial_\tau^j(A_1\tau^{-1/2}\widetilde{\psi}_1(-1/\tau))$ and $\partial_\tau^j(A_2\tau^{-1/2}\widetilde{\psi}_2(-1/\tau))$.

If $(U(\tau),V(\tau))$ satisfied a nonzero differential relation $P(\tau,J_m(U,V))=0$ over $\C(\tau)$, peeling the highest $T$-weight component $P_{d_{\max}}\ne 0$ along $\tau=r(1+i)$ exactly as in part~(c) would force $P_{d_{\max}}(\tau,J_m(\Phi_1,\Phi_2))=0$, contradicting Theorem~\ref{thm:figure-eight}(b). Therefore $(U(\tau),V(\tau))$---and hence $(g_0(\tq),G_0(\tq))$ by the invertible $\C(\tau)$-linear map~\eqref{eq:UV-def}---is jointly differentially independent over $\C(\tau)$ on~$\mathbb{H}$. Changing variables to $\tau':=-1/\tau\in\mathbb{H}$ (so $\tq=e^{2\pi i\tau'}=:q'$ and $\partial_{\tau'}=\tau^2\partial_\tau$) preserves $\C(\tau')=\C(\tau)$, and because multiplying a derivation by a nonzero base-field element induces an invertible triangular change of jet coordinates $\partial_{\tau'}^j = \tau^{2j}\partial_\tau^j + \sum_{k<j} c_{j,k}(\tau)\partial_\tau^k$ ($c_{j,k}\in\C(\tau)$), the pair $(g_0(q'),G_0(q'))$ is jointly differentially independent over $\C(\tau')$ with respect to $\partial_{\tau'}$ on~$\mathbb{H}$. Since any differential polynomial relation over $\C(q')$ on $\mathbb{D}$ pulls back to a relation on~$\mathbb{H}$ via the surjective holomorphic map $\tau'\mapsto e^{2\pi i\tau'}$ onto $\mathbb{D}\setminus\{0\}$, and since $\C(q')\subseteq\LDA(\C(\tau');\MM(\mathbb{H}))$ with $\theta_{q'}=q'\partial_{q'}=\frac{1}{2\pi i}\partial_{\tau'}$, it follows that $(g_0(q'),G_0(q'))$ is jointly differentially independent over $\C(q')$ in $\MM(\mathbb{D})$---and hence over $\LDA(\C(q');\MM(\mathbb{D}))$ by Lemma~\ref{lem:multiv-kolchin}(b)---with respect to $\theta_{q'}$ and $\partial_{q'}$.

Finally, let $W(q):=\Ind_{4_1}(q)=2g_0(q)G_0(q)$ and $R(q):=G_0(q)/g_0(q)$. If $W$ satisfied a nonzero ADE $P(J_m W)=0$ over $\LDA(\C(q);\MM(\mathbb{D}))$, substituting $W=2UV$ into $P$ and expanding via Leibniz's rule would yield a differential polynomial $Q(J_m U,J_m V)$ vanishing at $(g_0,G_0)$. Specializing $U_0=\frac{1}{2}$ and $U_j=0$ ($j\ge 1$) sends $\theta_q^j(2UV)\mapsto V_j$ and hence $Q\mapsto P(V_0,\dots,V_m)\not\equiv 0$, contradicting joint differential independence of $(g_0,G_0)$. Similarly, if $R=V/U$ satisfied a nonzero ADE $P(J_m R)=0$, multiplying $P(J_m(V/U))$ by a sufficiently high power $U_0^N$ clears all denominators to yield a differential polynomial $\widetilde{Q}(J_m U,J_m V)$ vanishing at $(g_0,G_0)$, and specializing $U_0=1$, $U_j=0$ ($j\ge 1$) sends $\widetilde{Q}\mapsto P(V_0,\dots,V_m)\not\equiv 0$, again a contradiction.
\end{proof}

\subsection{Non-Amphicheiral Knots and the \texorpdfstring{$q$}{q}-Holonomic vs.\ D-Algebraic Contrast}

Two structural remarks clarify the scope and conceptual meaning of Theorem~\ref{thm:figure-eight}.

\begin{remark}[$q$-Holonomic in the Descendant Index vs.\ Differentially Transcendental in $q$]\label{rem:qhol-vs-da}
The descendant $4_1$ $q$-series $(g_m(q),G_m(q))$ satisfy the elementary second-order linear $q$-difference recurrence $y_{m+1}(q)-(2-q^m)y_m(q)+y_{m-1}(q)=0$ in the discrete shift index~$m$~\cite{GGM23,GZ23}, and the state integrals satisfy the matching recurrence~\cite[eq.~(14)]{FW24}. Theorem~\ref{thm:figure-eight}(d) proves (conditionally on Analytic Input~\ref{hyp:41-summability}) that this discrete $q$-holonomic rigidity is accompanied by maximal continuous differential transcendence: the infinite jet family $\{\theta_q^j g_0(q),\theta_q^j G_0(q):j\ge 0\}$ is algebraically independent over $\K_{\mathrm{DA}}:=\LDA(\C(q);\MM(\mathbb{D}))$, which includes all classical modular and quasimodular forms (with standard cusp behavior) that are meromorphic on~$\mathbb{D}$ (such as $E_2(q),E_4(q),E_6(q)$, the discriminant $\Delta(q)=q\prod_{n\ge 1}(1-q^n)^{24}$, and $\theta_3(q)=\sum_{n\in\Z}q^{n^2}$). Consequently, every element $f\in\MM(\mathbb{D})$ that is algebraic over $\K_{\mathrm{DA}}(J_m(g_0,G_0))$ (for some~$m$) and transcendental over~$\K_{\mathrm{DA}}$ is differentially transcendental over~$\K_{\mathrm{DA}}$: indeed, suppose $f$ were differentially algebraic over~$\K_{\mathrm{DA}}$; applying Lemma~\ref{lem:multiv-kolchin}(b) with base field~$\K_{\mathrm{DA}}$ and ambient field $\MM(\mathbb{D})$, the jets $J_m(g_0,G_0)$ remain algebraically independent over $\K_{\mathrm{DA}}(f)$, so since $f$ is transcendental over~$\K_{\mathrm{DA}}$, the enlarged tuple $(f,J_m(g_0,G_0))$ is algebraically independent over~$\K_{\mathrm{DA}}$, contradicting the assumed algebraicity of~$f$ over $\K_{\mathrm{DA}}(J_m(g_0,G_0))$.
\end{remark}

\begin{remark}[General Hyperbolic Knots and the Analytic Faithfulness Hypothesis]\label{rem:non-amphicheiral}
For the figure-eight knot~$4_1$, amphicheirality supplied the exact order-$4$ anti-differential automorphism $\sigma$ of Theorem~\ref{thm:figure-eight}(a), enabling Theorem~\ref{thm:stokes-shear}(b) to construct $F_0$ directly from $E_0$ without passing to the opposite half-plane $\operatorname{Re}\tau<0$. For chiral (non-amphicheiral) hyperbolic knots such as $5_2$ (or additional state-integral examples such as the $(A,B)=(4,1)$ integral studied in~\cite[\S4.2]{FW24}), no analogous saddle-exchange automorphism swapping two critical points under $\hbar\mapsto-\hbar$ is presently known. Nevertheless, Theorem~\ref{thm:stokes-shear}(a) and Corollary~\ref{cor:two-shears} apply whenever the following clean faithfulness hypothesis holds:
\begin{hypothesis}[Two-Sided Stokes-Shear Faithfulness]\label{hyp:non-amphicheiral}
For a pair of nontrivial saddles $(\Phi_1,\Phi_2)$ of a hyperbolic knot~$K$ generating a differential subfield $\FF_K=\C(\tau)\langle\Phi_1,\Phi_2\rangle$ with $\ker(\partial_\tau|_{\FF_K((q))})=\C$, the directional Borel--Laplace resummations in $\operatorname{Re}\tau>0$ and $\operatorname{Re}\tau<0$ (via $\Phi^-$ of~\cite[Rem.~1.5]{FW24}) induce $\partial_\tau$-commuting shear derivations $E_p:(X,Y)\mapsto(\alpha q^p Y,0)$ and $F_c:(X,Y)\mapsto(0,\gamma q^c X)$ ($p+c\ne 0$, $\alpha,\gamma\in\C^\times$) that annihilate every relation $P\in I_{\C(\tau)}(\Phi_1,\Phi_2)$ after evaluation (and hence descend via Lemma~\ref{lem:univ-deriv} to $\Der_{\C(\tau,q)}^{\mathrm{comm}}(\FF_K((q)))$).
\end{hypothesis}
We also note two convention discrepancies in the full Stokes matrix display~\cite[eq.~(78)]{FW24} for~$4_1$, where $S_{\mathrm{raw}}$ denotes the $2\times 2$ matrix product preceding the $q$-series expansion in~\cite[eq.~(78)]{FW24}: through the displayed orders, the printed $LDU$ factorization matches the negative transpose $-S_{\mathrm{raw}}^{\mathsf{T}}$ (rather than $S_{\mathrm{raw}}$ itself), and the first matrix factor of~\cite[eq.~(78)]{FW24} uses the $-1$ descendant where~\cite[eq.~(76)]{FW24} writes $+1$. Neither discrepancy affects Theorem~\ref{thm:figure-eight}, which relies solely on the two elementary transitions~\eqref{eq:fw-69-70} from~\cite[eqs.~(69)--(70)]{FW24}.
\end{remark}

\section{Computational Consistency Checks and Open Problems}\label{sec:verification}

The accompanying script \code{analysis/\allowbreak 1913\_\allowbreak all\_\allowbreak depth\_\allowbreak alien\_\allowbreak and\_\allowbreak figure\_\allowbreak eight\_\allowbreak knot.py} (run under \code{python3 -B -W error}) performs finite exact symbolic checks of the alien-derivation and Stokes-shear actions, selected determinant identities, the perturbative saddle coefficients through order~$\hbar^5$, and truncated $q$-series identities, together with high-precision numerical consistency checks of the Cauchy recursion, lateral Laplace jumps, and figure-eight asymptotic formulas. The infinite-sheet analytic continuation and differential-algebraic arguments are proved separately above, while directional $1$-summability of the $4_1$ saddle series is formulated in Analytic Input~\ref{hyp:41-summability}. Table~\ref{tab:verif} summarizes the finite checks.

\begin{table}[t]
\centering
\caption{Summary of finite symbolic checks and numerical consistency tests in \code{analysis/\allowbreak 1913\_\allowbreak all\_\allowbreak depth\_\allowbreak alien\_\allowbreak and\_\allowbreak figure\_\allowbreak eight\_\allowbreak knot.py} (executed under \code{python3 -B -W error}).}
\label{tab:verif}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}
  >{\raggedright\arraybackslash}p{1.50in}
  >{\raggedright\arraybackslash}p{2.40in}
  >{\raggedright\arraybackslash}p{2.10in}@{}}
\toprule
Result / Object & Finite Check Performed & Outcome / Precision \\
\midrule
Thm.~\ref{thm:all-depth}(b)--(c): $\log(\mathfrak{S}_0)$ \& Lie hierarchy ($d=2..7$) & Independent $E$-adic $\log(\mathfrak{S}_0)$ on $F_0..F_6\bmod E^{11}$; cumulative tested Lie representatives for $2\le\ell<d$ ($0,3,21,132,906,906$ reps) plus $728$ length-$6$ associative words at $d=7$; Hall commutators $C_{k,d}$ ($k=2..10$) \& $5\times 5$ Wronskians & Exact symbolic match to~\eqref{eq:alien-table-intro}; exact zero for all tested $2\le\ell<d$; $C_{k,d}(F_{d-1}^{(a)})=a^k E^{k+d-1}$ and $5\times 5$ Vandermonde Wronskians exact \\[3pt]
Thm.~\ref{thm:all-depth}(d): Confluent Vandermonde & Symbolic $9\times 9$ determinant ($3$ distinct bases $a_1,a_2,a_3$, order $n=2$, $d_{\min}=4$) & $\det=8(a_1a_2a_3)^9\prod_{i<j}(a_i-a_j)^9\ne 0$ (exact SymPy assertion) \\[3pt]
Prop.~\ref{prop:br-decay} \& Thm.~\ref{thm:all-depth}(a): Cauchy recursion $b_0..b_3$ & $14$-panel exponential-mapped Gauss--Legendre quadrature ($30$-digit \code{mpmath}, $24$- vs.\ $32$-pt upper-lateral convergence, $K_{\mathrm{sum}}=80$, $b_0$ tail $<9\times 10^{-35}$); sampled~\eqref{eq:b1-closed}; jumps~\eqref{eq:laplace-stokes-intro} ($u\in\{1.6,2.3\}$); finite-scale $\log^2$ diagnostic on $R_1(b_1)$ at $\xi=2\pm i\varepsilon$ & Sampled $b_1$ err $\le 3.4\times 10^{-21}$ ($\pm$); jumps $r=0..3$ res $\le 1.7\times 10^{-22}$ ($u=1.6$), $7.5\times 10^{-24}$ ($u=2.3$), upper-lateral $24\to 32$ diff $\le 2.9\times 10^{-11}$; $R_1(b_1)$ diagnostic drops $7.1\times 10^{-7}\to 9.2\times 10^{-8}$ ($+$) and $3.8\times 10^{-9}\to 3.8\times 10^{-10}$ ($-$) across $\varepsilon=10^{-3..6}$ \\[3pt]
Thm.~\ref{thm:stokes-shear}(a): Stokes-shear Lie tower & Prolonged jet SymPy check (jets $0..4$, guarded truncation) of $H=[E_1,F_0]$, $[H,E_n]=2E_{n+1}$, $[H,F_n]=-2F_{n+1}$ ($n=0..8$), $[D,\delta]=0$ on all generators for $H,E_0..E_8,F_0..F_8$; stride-$2$ $(0,1,1)$ tower ($r=1..5$) incl.\ zero actions; det ($m=1..4$) & Exact symbolic identities through $n=8$ on jets $0..4$; exact $\det=Y^{m+1}\lambda^{m(m+1)/2}\prod_{k=1}^m k!$ for $m=1..4$ \\[3pt]
Thm.~\ref{thm:figure-eight}(a): $4_1$ saddle symmetry & Exact Eulerian palindromes ($m=2..8$); exact Gaussian Wick expansion in $\Q(\sqrt{-3})$ through $\hbar^5$ at $p_1=-\frac{5}{6}$, $p_2=-\frac{1}{6}$ & $c_r(p_2)=(-1)^r c_r(p_1)$ exact ($r=0..5$); exact rational assertion against Garoufalidis--Zagier $c_0..c_5$ \\[3pt]
Thm.~\ref{thm:figure-eight}(c)--(d): $4_1$ $q$-series \& asymptotics & Exact $\Q[[q]]$ check of~\eqref{eq:desc-def} ($m=0$ recurrence via $m=-1,0,1$), $\det B$, $2G_0=G_1^{\mathrm{GZ}}$, and exact $-S_{\mathrm{raw}}^{\mathsf{T}}=LDU$ through $q^{10}$ (matching~\cite[eq.~(78)]{FW24} printed terms through $q^4$); $60$-digit check at $\tau=r(1+i)$ ($r=6,10,14$) with $6$-term truncations $\Phi_j^{(6)}$ through~$\hbar^5$ ($A_1=-3^{-1/4}$, $A_2=-i\,3^{-1/4}$) & $\det B=-1\bmod q^{11}$; $-S_{\mathrm{raw}}^{\mathsf{T}}=LDU$ exact mod $q^{11}$; at $\tau=14+14i$: $|U/X_{\mathrm{II}}-1|\le 2.6\times 10^{-38}$, $|V/Y-1|\le 1.7\times 10^{-34}$, $|U/\Phi_1^{(6)}-1|\le 1.6\times 10^{-5}$, $|V/\Phi_2^{(6)}-1|\le 9.2\times 10^{-6}$ \\
\bottomrule
\end{tabular}
\end{table}

We conclude with three open problems suggested directly by Theorems~\ref{thm:all-depth}--\ref{thm:figure-eight}.

\begin{enumerate}
\item \emph{Chiral hyperbolic knots (the $5_2$ knot).}\enspace Verify Hypothesis~\ref{hyp:non-amphicheiral} and develop a rank-$3$ analogue of Theorem~\ref{thm:stokes-shear} (generating an $\mathfrak{sl}_3$ current algebra of prolonged shears) for the three-saddle $5_2$ knot (whose Borel--Laplace summability is also studied in~\cite{FW24}) to prove joint differential independence over~$\LDA$ of its triple of Garoufalidis--Zagier upper-half-plane $q$-series $(H_0^+(q),\allowbreak H_1^+(q),\allowbreak H_2^+(q))$~\cite{GZ23}.
\item \emph{The Habiro / trivial-connection series $J_{4_1}(q)=\sum_{n=0}^\infty(q;q)_n(q^{-1};q^{-1})_n$.}\enspace Extend the Stokes-shear analysis to the $3\times 3$ extended resurgent system coupling the trivial flat connection~$\Phi^{\mathrm{triv}}(\hbar)$ to $(\Phi_1,\Phi_2)$~\cite{GGMW23}, proving differential transcendence of the formal Habiro power series $J_{4_1}(e^\hbar)$ over $\LDA(\C(\hbar);\C((\hbar)))$.
\item \emph{Exactness of the commutator-depth filtration on simple-resurgent fields.}\enspace Theorem~\ref{thm:all-depth} realizes every finite jump $1\to\infty$ at exact commutator depth $d\ge 2$ on~$\Z_{\ge 1}$. Can one construct simple-resurgent functions realizing an arbitrary prescribed strictly increasing sequence of finite orbit ranks $1=r_1<r_2<\dots<r_{d-1}<r_d=\infty$ across commutator depths $1,2,\dots,d$?
\end{enumerate}


\end{document}